\documentclass[11pt]{article}
\usepackage{authblk}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{microtype,enumitem,xurl,longtable}
\usepackage{tikz}
\usetikzlibrary{decorations.pathreplacing}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\renewcommand{\thesubsection}{\thesection\alph{subsection}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\newcommand{\HH}{\mathcal H}
\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}

\newcommand{\BB}{\mathcal B}
\newcommand{\II}{\mathcal I}
\newcommand{\EE}{\mathbb E}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\ip}[2]{\left\langle#1,#2\right\rangle}
\newcommand{\dg}{\mathrm{dg}}
\newcommand{\sh}{\mathrm{sh}}
\DeclareMathOperator{\ran}{ran}

\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\ord}{ord}
\numberwithin{equation}{section}
\allowdisplaybreaks
\setlist[enumerate]{itemsep=3pt,topsep=5pt}
\title{A Hilbert space operator without
non-trivial closed invariant subspaces: The coupled-block construction explained}
\author{Catalin Badea}
\affil{
Department of Mathematics and Statistics, University of Reading, United Kingdom,\\
and UMR 8524 -- Laboratoire Paul Painlev\'e, Universit\'e de Lille, France\\
\texttt{c.badea@reading.ac.uk}, \texttt{cbadea@univ-lille.fr}\\
\url{https://www.reading.ac.uk/maths-and-stats/staff/catalin-badea}
}
\date{\normalsize\textit{Preliminary version}}

\begin{document}
\maketitle

\begin{abstract}
The invariant subspace problem asks whether every bounded linear
operator on a separable infinite-dimensional complex Hilbert space has
a closed invariant subspace other than zero and the whole space.
This note gives a self-contained and detailed proof of the
counterexample presented in the December 2026 preprint by Claude
(Anthropic). The construction is intricate but uses no difficult
concepts. It should be conceptually accessible to readers who know
linear algebra and the basic theory of Hilbert spaces. The
counterexample is the limit, in the operator norm, of nilpotent
operators, each of which acts as one and the same nilpotent matrix in
infinitely many copies of a finite-dimensional space; each matrix is a
small perturbation of many copies of the preceding one. With one
additional smallness condition on the perturbations, the limit
operator is quasinilpotent.
\end{abstract}


\tableofcontents
\clearpage

\section{Introduction}

\subsection{The problem and the theorem}\label{sec:results}
Let $\HH$ be a complex Hilbert space and let $T:\HH\to\HH$ be a
bounded linear operator. A closed linear subspace $M\subset\HH$ is
called \emph{invariant} under $T$ if $TM\subset M$, that is, if
$Tu\in M$ for every $u\in M$. The subspaces $0$ and $\HH$ are
invariant under every operator; an invariant subspace is called
\emph{non-trivial} if it is different from both.

In two situations non-trivial closed invariant subspaces exist for
elementary reasons.
\begin{itemize}[itemsep=2pt,topsep=4pt]
\item If $2\le\dim\HH<\infty$, then $T$ has an eigenvector, and the
 line spanned by an eigenvector is a non-trivial invariant subspace.
\item If $\HH$ is not separable, take any vector $u\ne0$. The closure
 of the linear span of $u,Tu,T^2u,\dots$ is a closed invariant
 subspace; it is non-zero, and it is separable, hence different from
 $\HH$.
\end{itemize}
The \emph{invariant subspace problem} is the question in the remaining
case: does every bounded linear operator on a separable
infinite-dimensional complex Hilbert space have a non-trivial closed
invariant subspace? We refer to \cite{RR,CP} for the history of the
problem and for the many classes of operators which are known to have
invariant subspaces; the best known result of this kind is
Lomonosov's theorem \cite{Lom}, which covers every operator that is
not a multiple of the identity and commutes with a non-zero compact
operator. On some Banach spaces, operators without non-trivial closed
invariant subspaces were constructed by Enflo \cite{Enf} and Read
\cite{Rea1,Rea2}. Of particular relevance to part~(b) below,
Read~\cite{ReaQ} constructed a quasinilpotent operator on $\ell_1$
without a non-trivial closed invariant subspace. Read even
constructed an operator on $\ell_1$ without non-trivial closed
invariant subsets~\cite{ReaIsr}. On the other hand, every bounded
linear operator on the Banach space of Argyros and Haydon~\cite{AH}
has a non-trivial closed invariant subspace.

For Hilbert spaces, and more generally for reflexive Banach spaces,
the problem remained open, and specialists were divided as to whether
the answer would be positive or negative. Several affirmative
approaches and solutions have been proposed; see the references
in~\cite[Section~7]{CL}. The recent preprint of Claude
(Anthropic)~\cite{CL} presents a Hilbert space counterexample and is
accompanied by a Lean formalisation of the existence result.

The aim of this manuscript is to study the construction
in~\cite{CL}: the proof of the following theorem is self-contained
and detailed. At the time of writing, the author believes that he
understands the general idea and has verified almost all of the
technical details in full. The hope is to offer the reader a more
detailed account of the construction than the five pages
of~\cite{CL}.

\begin{theorem}[An operator without non-trivial invariant subspaces]
\label{thm:main}
Let $\HH$ be a separable infinite-dimensional complex Hilbert space.
There is a bounded linear operator $T$ on $\HH$ with the following
properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $T$ has no non-trivial closed invariant subspace.
 Equivalently, for every pair of unit vectors $\xi,\zeta\in\HH$ there
 is a polynomial $q$, divisible by $z^2$, such that
 \[
  \re\ip{q(T)\xi}{\zeta}>0 .
 \]
\item $T$ is \emph{quasinilpotent}: $\norm{T^k}^{1/k}\to0$ as
 $k\to\infty$. In particular, the spectrum of $T$ is $\{0\}$.
\item $T$ is the limit, in the operator norm, of a sequence of
 nilpotent operators, and $\norm T\le1$.
\end{enumerate}
\end{theorem}

\smallskip\noindent
\emph{The criterion.} In part~(a), the second sentence implies the
first, and this implication is all that we shall need. Indeed,
suppose that $M$ is a non-trivial closed invariant subspace of $T$,
and choose unit vectors $\xi\in M$ and $\zeta\in M^\perp$. Since $M$
contains $T^j\xi$ for every $j\ge0$, it contains $q(T)\xi$ for every
polynomial $q$, and therefore
\[
 \ip{q(T)\xi}{\zeta}=0\qquad\text{for every polynomial }q .
\]
This contradicts the second sentence. We shall say that an operator
$A$ \emph{pairs} a vector $v$ with a vector $w$ if $\ip{Av}{w}\ne0$.
In this language, the absence of invariant subspaces will be proved by
exhibiting, for any two unit vectors, a polynomial in $T$ which pairs
them. (The converse implication holds for every operator on a space
of dimension at least $2$; this is why the theorem says
``equivalently''. See Proposition~\ref{prop:criterion-converse}.)

\smallskip\noindent
\emph{The shape of the construction.} The operator $T$ is obtained
from finite-dimensional objects. The construction produces nilpotent
matrices $t_0,t_1,t_2,\dots$, acting on spaces $K_0,K_1,K_2,\dots$ of
rapidly increasing dimensions. The space $K_{n+1}$ is an orthogonal
sum of copies of $K_n$, and $t_{n+1}$ is a small perturbation of the
operator which acts as $t_n$ in each of these copies. The matrices
$t_n$ act on different spaces, so to discuss convergence in the
operator norm we must first realise them on a common space. Each
$t_n$ has a natural counterpart $\widehat t_n$ on one fixed
Hilbert space $\HH$, which acts as $t_n$ in each of infinitely many
copies of $K_n$, and the operators $\widehat t_n$ converge in the
operator norm. Their limit is $T$.

Each $\widehat t_n$ has many invariant subspaces. The perturbations
are arranged so that the invariant subspaces which are visible at one
stage are destroyed at the next (Remark~\ref{rem:old-subspaces}). This
alone would not exclude invariant subspaces which appear only in the
limit. The proof therefore works with two arbitrary vectors of $\HH$,
and it needs a second idea, the comparison of two different stages of
the construction, which is explained in Section~\ref{sec:outline-limit}.

\subsection{About this note}\label{sec:about}
The existence of an operator as in Theorem~\ref{thm:main}(a), and the
construction which proves it, are due to Claude
(Anthropic)~\cite{CL}; nothing in part~(a) is new here, and the proof
in \cite{CL} already produces polynomials divisible by $z^2$. The aim
of this note is expository: to present the construction slowly, to
motivate each of its ingredients, and to give every argument in full,
including the routine ones. It is written for a reader who has
followed a first course in linear algebra and a first course on
Hilbert spaces.

Compared with \cite{CL}, the presentation differs in four respects.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item The family of small complex numbers on which one step of the
 construction depends, the \emph{multipliers}, is obtained by
 cancelling one Taylor coefficient at a time
 (Lemma~\ref{lem:multipliers}); \cite{CL} obtains it from the binomial
 series and a bound for the roots of its truncations.
\item In Lemma~\ref{lem:grid-criterion}, we explain the significance of the polynomial congruence satisfied by the multipliers. The congruence is sufficient for this step of the proof, but it is also a necessary consequence of the structure imposed on the construction.
\item The passage to the limit is separated from the construction of
 the matrices $t_n$. We isolate four properties of the sequence
 $(t_n)$ in the definition of a \emph{tower}
 (Definition~\ref{def:tower}) and prove, directly rather than by
 contradiction, that these four properties alone imply
 Theorem~\ref{thm:main}(a) (Theorem~\ref{thm:tower}).
\item One further smallness condition on the perturbations makes the limit operator quasinilpotent
 (Section~\ref{sec:quasinilpotent}). This is part~(b) of the theorem;
 it is not in \cite{CL}.
\end{enumerate}
For readers comparing the two proofs, the following table lists the
notation and the statements which play the same role in each.
\begin{center}
\begin{tabular}{@{}lll@{}}
\textit{Object} & \textit{In \cite{CL}} & \textit{Here}\\[2pt]
Finite-stage operator on $K_n$ & $T_n$ & $t_n$\\
Its amplification to the limit space & $\widehat T_n$ & $\widehat t_n$\\
Operator acting as $A$ in every slot & $A\otimes1$ & $A\otimes I_D$\\
Multipliers; the step & Lemma~3.1; Lemma~3.2 &
 Lemma~\ref{lem:multipliers}; Proposition~\ref{prop:step}\\
Bound for the Split error at level $n$ & $\gamma_n$ & $\Gamma_n$\\
Truncation error at level $N$ & $\delta_N$ (a sum) & $\delta_N$ (a product)
\end{tabular}
\end{center}
To compare the Split estimates, write $A=\sum_{j=2}^{d-1}a_jt^j=t^2p_A(t)$
in both papers. The coefficient bound in \cite{CL}, which we denote
here by $L_{\mathrm{CL}}(t)$, uses the weights $j-1$: the coefficient
of $z^{j-2}$ in $p_A$ is $a_j$, with weight $(j-2)+1$. Our $L(t)$ in
\eqref{eq:L} uses the weights $j$. Both definitions take the supremum
of the weighted sum over $A\in\II_1(t)$ and then the maximum with $1$.
Since $j-1\le j\le 2(j-1)$ for $j\ge2$,
\[
 L_{\mathrm{CL}}(t)\le L(t)\le 2L_{\mathrm{CL}}(t).
\]
Thus the bounds for one step are $24L_{\mathrm{CL}}(t)\tau$ and
$18L(t)\tau$, respectively; the numerical coefficients alone do not
tell us which bound is smaller. Example~\ref{ex:L} illustrates the
difference. Our choice of weights allows all three estimates in
Lemma~\ref{lem:poly} to use the same $L(t)$.

The number $\delta_N$ is the sum of $\norm{\xi-P_N\xi}$ and
$\norm{\zeta-P_N\zeta}$ in \cite{CL}, and their product in
Theorem~\ref{thm:tower}.

Section~6 of~\cite{CL} explains that the Lean proof takes the strong
limit (that is, the limit on each vector) of the finite-stage
operators extended by zero. The written proof in~\cite{CL}, like the
one below, takes the norm limit of their amplifications. For a fixed
choice of blocks and embeddings the two limits give the same
operator: the extension of $t_n$ by zero is $\widehat t_n P_n$, where
$P_n$ is the orthogonal projection onto $K_n$, and
$\widehat t_nP_nu\to Tu$ for every vector $u$; see
\eqref{eq:zero-extensions} in Section~\ref{sec:limit-operator}. The
extensions by zero do not converge to $T$ in the operator norm: their
distance from $T$ is at least $\norm T$ and tends to $\norm T$, by
\eqref{eq:zero-extensions-norm}. This is why the written proofs, which
need convergence in norm, use the amplifications. The formalised
existence theorem concerns the absence of invariant subspaces; it does
not assert the quasinilpotence in Theorem~\ref{thm:main}(b).

\subsection{Prerequisites and conventions}\label{sec:conventions}
We collect here the notation and the standard facts which are used
throughout. A reader may skim this section and return to it when
needed; an index of the notation introduced in the course of the
construction is given in the appendix.

\smallskip\noindent
\emph{Hilbert spaces and operators.} All Hilbert spaces are complex.
The inner product $\ip uv$ is linear in $u$ and conjugate-linear in
$v$, and $\norm u=\ip uu^{1/2}$. A \emph{subspace} is a linear
subspace. For Hilbert spaces $X$ and $Y$ we write $\BB(X,Y)$ for the
bounded linear operators from $X$ to $Y$ and $\BB(X)=\BB(X,X)$; the
word \emph{operator} always means bounded linear operator. The norm of
an operator is $\norm A=\sup\{\norm{Au}:\norm u\le1\}$, so that
$\norm{AB}\le\norm A\norm B$. The adjoint $A^*\in\BB(Y,X)$ of
$A\in\BB(X,Y)$ is defined by $\ip{Au}{v}=\ip{u}{A^*v}$, and
$\norm{A^*}=\norm A$. We write $\ker A=\{u:Au=0\}$ and $\ran A=AX$.
\begin{itemize}[itemsep=2pt,topsep=4pt]
\item $A$ is a \emph{contraction} if $\norm A\le1$, and an
 \emph{isometry} if $\norm{Au}=\norm u$ for all $u$, equivalently if
 $A^*A=I$. A surjective isometry is called \emph{unitary}.
\item For a closed subspace $M\subset X$, $M^\perp$ is its orthogonal
 complement and $P_M$ the orthogonal projection of $X$ onto $M$. The
 vector $P_Mu$ is the point of $M$ nearest to $u$.
\item A closed subspace $M$ \emph{reduces} $A\in\BB(X)$ if both $M$
 and $M^\perp$ are invariant under $A$. This holds if and only if $M$
 is invariant under both $A$ and $A^*$, and if and only if
 $P_MA=AP_M$.
\end{itemize}

\smallskip\noindent
\emph{Identity operators.} For a Hilbert space $X$ we write $I_X$ for
the identity operator on $X$, and for a positive integer $D$ we write
$I_D$ for the $D\times D$ identity matrix. An unadorned $I$ denotes the
identity on the space on which the operators under discussion act.

\smallskip\noindent
\emph{Polynomials.} We write $\CC[z]$ for the polynomials in one
variable $z$ with complex coefficients, and $z^k\,\CC[z]$ for the
polynomials which are divisible by $z^k$, that is, whose coefficients
of $1,z,\dots,z^{k-1}$ vanish. For $q(z)=\sum_kc_kz^k$ and an operator
$A\in\BB(X)$ we put $q(A)=\sum_kc_kA^k$, where $A^0=I$. For polynomials
$f$ and $g$ and an integer $d\ge1$, the congruence
\[
 f\equiv g\pmod{z^d}
\]
means that $f-g$ is divisible by $z^d$, that is, that $f$ and $g$ have
the same coefficients in all degrees less than $d$. Congruences can be
multiplied: if $f_1\equiv g_1$ and $f_2\equiv g_2\pmod{z^d}$, then
$f_1f_2\equiv g_1g_2\pmod{z^d}$.

\smallskip\noindent
\emph{Nilpotent and quasinilpotent operators.} An operator $A\in\BB(X)$
is \emph{nilpotent} if $A^k=0$ for some integer $k\ge1$. A vector $e$
is \emph{cyclic} for $A\in\BB(X)$ if the closed linear span of
$e,Ae,A^2e,\dots$ is $X$. In finite dimensions this means simply that
these vectors span $X$. The \emph{spectrum}
$\sigma(A)$ of $A\in\BB(X)$ is the set of complex numbers $\lambda$
for which $A-\lambda I$ is not invertible in $\BB(X)$, and $A$ is
\emph{quasinilpotent} if $\norm{A^k}^{1/k}\to0$; the relation between
the two notions is recalled, with proof, in
Section~\ref{sec:quasinilpotent}.

\smallskip\noindent
\emph{Integer parts.} For a real number $a$, $\lceil a\rceil$ denotes
the least integer which is not less than $a$, and $\lfloor a\rfloor$
the greatest integer which is not greater than $a$.

\smallskip\noindent
\emph{Four standard facts.} The following facts will be used several
times.
\begin{enumerate}[label=\textup{(F\arabic*)},leftmargin=3.2em]
\item\label{F:diag} \emph{Operators which respect an orthogonal
 decomposition.} Let $X=X_1\oplus\cdots\oplus X_r$ be an orthogonal
 decomposition, let $Y_1,\dots,Y_r$ be mutually orthogonal subspaces
 of a Hilbert space $Y$, and let $A\in\BB(X,Y)$ map each $X_j$ into
 $Y_j$. Then $\norm A=\max_j\norm{A|_{X_j}}$. Indeed, for
 $u=u_1+\dots+u_r$ with $u_j\in X_j$ the vectors $Au_j$ are mutually
 orthogonal, so
 $\norm{Au}^2=\sum_j\norm{Au_j}^2\le\max_j\norm{A|_{X_j}}^2\sum_j\norm{u_j}^2$.
 This gives the upper bound; the reverse bound follows by taking $u$
 in a single $X_j$.
\item\label{F:telescope} \emph{Powers of two contractions.} If $A$ and
 $B$ are contractions on the same space, then
 $\norm{A^k-B^k}\le k\norm{A-B}$ for every $k\ge1$. This follows from
 the telescoping identity
 \[
  A^k-B^k=\sum_{j=0}^{k-1}A^j(A-B)B^{k-1-j},
 \]
 in which each of the $k$ terms has norm at most $\norm{A-B}$.
\item\label{F:compact} \emph{Compactness in finite dimensions.} In a
 finite-dimensional normed space every closed bounded set is compact,
 and a continuous real function on a non-empty compact set attains
 its maximum and its minimum. Moreover any two norms on such a space
 are equivalent; in particular a norm is bounded on every set which
 is bounded for another norm.
\item\label{F:dense} \emph{Increasing subspaces.} Let
 $K_0\subset K_1\subset\cdots$ be closed subspaces of a Hilbert space
 $\HH$ whose union is dense, and let $P_n$ be the orthogonal
 projection onto $K_n$. Then $\norm{u-P_nu}\to0$ for every $u\in\HH$.
 Indeed, given $\epsilon>0$ choose $m$ and $b\in K_m$ with
 $\norm{u-b}<\epsilon$; for $n\ge m$ the vector $P_nu$ is the point of
 $K_n$ nearest to $u$, and $b\in K_n$, so
 $\norm{u-P_nu}\le\norm{u-b}<\epsilon$.
\end{enumerate}

\subsection{Organisation, and how to read this note}
Section~\ref{sec:outline} explains the whole construction without
proofs. It is meant to be read first, and again after the details; no
later proof depends on it. The proof proper is contained in
Sections~\ref{sec:blocks}--\ref{sec:quasinilpotent}.
\begin{itemize}[itemsep=2pt,topsep=4pt]
\item Section~\ref{sec:blocks} studies the building bricks: nilpotent
 matrices with a cyclic vector, called \emph{blocks}.
\item Section~\ref{sec:multipliers} constructs the multipliers, a
 family of small complex numbers satisfying a polynomial congruence.
\item Section~\ref{sec:step} contains the crux of the argument. It shows how to couple many copies of a given 
block into a single larger block; this is the key step, formalised in Proposition~\ref{prop:step})   (\emph{the step}).
\item Section~\ref{sec:tower} iterates the step. It defines towers,
 proves that they exist, and constructs the Hilbert space $\HH$ and
 the operator $T$.
\item Section~\ref{sec:limit} proves that $T$ has no non-trivial
 closed invariant subspace (\emph{the tower theorem},
 Theorem~\ref{thm:tower}).
\item Section~\ref{sec:quasinilpotent} proves that $T$ is
 quasinilpotent and completes the proof of Theorem~\ref{thm:main}.
\end{itemize}
The logical dependencies are simple. Blocks and multipliers give the
step; iterating the step gives a tower. From there the proof has two
independent branches:
\[
 \begin{aligned}
  \text{the tower axioms (T1)--(T4)} &\quad\Longrightarrow\quad
     \text{no non-trivial closed invariant subspace},\\
  \text{convergence in norm and (T5)} &\quad\Longrightarrow\quad
     \text{quasinilpotence}.
 \end{aligned}
\]
In particular, Section~\ref{sec:limit} uses only the four axioms of a
tower and can be read immediately after Sections~\ref{sec:blocks}
and~\ref{sec:tower}, with the step taken on trust.
Section~\ref{sec:remarks} contains concluding remarks. The main line
of the argument does not use the appendices: Appendix~\ref{app:complements}
contains complements which answer natural questions but are not needed
for the proof, and Appendix~\ref{sec:notation} is an index of notation.

\section{The idea of the construction}\label{sec:outline}

This section explains the construction without proofs. Nothing in it
is used formally later: every definition is repeated, and every claim
is proved, in Sections~\ref{sec:blocks}--\ref{sec:quasinilpotent}.
The construction answers two questions, which correspond to the two
halves of the proof.
\begin{itemize}[itemsep=2pt,topsep=4pt]
\item \emph{A finite-dimensional question.} How can polynomials in a
 single operator act differently on two copies of the same space?
\item \emph{A question about the limit.} How can a polynomial be found
 for two vectors which are given only after the operator has been
 constructed?
\end{itemize}
At this stage the reader will probably not see exactly what these two
questions mean. They are made precise in
Sections~\ref{sec:outline-step} and~\ref{sec:outline-limit}, and we
hope that by the end of the note everything will be clear.

\subsection{What has to be proved}
By the criterion of Section~\ref{sec:results}, it suffices to
construct an operator $T$ on $\HH$ such that
\begin{equation}\label{eq:criterion}
 \text{for all unit vectors $\xi,\zeta\in\HH$ there is a polynomial $q$
 with }\ip{q(T)\xi}{\zeta}\ne0 .
\end{equation}
In words: polynomials in $T$ must be able to move \emph{every} unit
vector $\xi$ to a vector which is not orthogonal to a
\emph{prescribed} unit vector $\zeta$. We shall obtain a little more,
namely a polynomial $q$ divisible by $z^2$ with
$\re\ip{q(T)\xi}{\zeta}>0$. Both refinements are imposed by the method;
the reasons are given in Remarks~\ref{rem:square}
and~\ref{rem:real-parts}.

\subsection{The finite-dimensional guide: a single chain}
In finite dimensions \eqref{eq:criterion} fails as soon as the
dimension is at least $2$, because of eigenvectors. The operators
which come closest to satisfying it are the nilpotent operators with a
cyclic vector. Let $t$ be such an operator on a space $K$ of dimension
$d$, with cyclic vector $e$. Then $K$ has the basis
$e,te,\dots,t^{d-1}e$, and $t$ maps each basis vector to the next one
and the last one to $0$:
\[
 e\ \xrightarrow{\ t\ }\ te\ \xrightarrow{\ t\ }\ t^2e\ \xrightarrow{\ t\ }\
 \cdots\ \xrightarrow{\ t\ }\ t^{d-1}e\ \xrightarrow{\ t\ }\ 0 .
\]
We call the pair $(K,t)$ a \emph{block} of size $d$. The chain starts
at $e$ and ends at $t^{d-1}e$. The invariant subspaces of a block
are the $d+1$ spaces
\[
 K=\ran t^0\supset\ran t\supset\ran t^2\supset\cdots\supset\ran t^d=0,
 \qquad \ran t^k=\spn\{t^je:j\ge k\},
\]
and nothing else (Lemma~\ref{lem:chain}). Polynomials in $t$ map each
range $\ran t^k$ into itself. More precisely, if $v$ lies in
$\ran t^k$ but not in
$\ran t^{k+1}$ (we say that $v$ has \emph{order} $k$), then the
vectors $p(t)v$, with $p$ a polynomial, fill exactly $\ran t^k$.
Hence, for a block,
\[
 \text{some polynomial in $t$ pairs $v$ with $w$}
 \quad\Longleftrightarrow\quad
 w\text{ is not orthogonal to }\ran t^k ,
\]
where $k$ is the order of $v$.
(Orthogonality refers to the inner product of $K$. The basis
$e,te,\dots$ need not be orthonormal, so this condition cannot be read
off from the coordinates of $w$ in that basis.) For example, the
condition holds if $w$ is not orthogonal to $\ran t^\ell$ for some
$\ell\ge k$, since $\ran t^\ell\subset\ran t^k$. It fails if
$v=t^{d-1}e$ and $w$ is orthogonal to $v$. In the informal discussion
which follows we say that $v$ has \emph{small order} when $k$ is
small, and we call $\ran t^\ell$ a \emph{late range} when $\ell$ is
large; a late range is spanned by the vectors
$t^\ell e,\dots,t^{d-1}e$ at the end of the chain.

The idea of the construction is to produce an operator $T$ on an
infinite-dimensional space which, at every finite scale, looks like
a block up to a small error. For a pair of vectors the two roles are
different: we want the starting vector to have small order in a
block and the test vector not to be orthogonal to a sufficiently
late range in that block. We explain next how passing to a larger
block produces these two properties for vectors from the old space.

\subsection{The step: coupling \texorpdfstring{$D$}{D} copies of a block}
\label{sec:outline-step}
Let $(K,t)$ be a block of size $d$ with $\norm t<1$, and let $\tau>0$
be small. Consider the orthogonal sum $K^D$ of $D$ copies of $K$,
called \emph{slots} and numbered $0,\dots,D-1$, and on it the
operator
\[
 x=t\otimes I_D ,
\]
which acts as $t$ in every slot. It consists of $D$ independent
chains of length $d$ and has far too many invariant subspaces. The
\emph{step} (Proposition~\ref{prop:step}) replaces $x$ by an operator
$S$ on $K^D$ such that $(K^D,S)$ is again a block: the $D$ chains are
joined into a single chain of length $dD$. The operator $S$ has three
properties.
\begin{itemize}[itemsep=2pt,topsep=4pt]
\item \emph{Near}: $\norm{S-x}\le\tau$. The new block is a small
 perturbation of $D$ copies of the old one.
\item \emph{Reach}: polynomials in $S$ pair, with a definite positive
 lower bound $\mu$, every vector $v$ whose component in the
 \emph{first} slot is not small with every vector $w$ whose
 component in the \emph{last} slot is not small. A vector with a
 non-zero first-slot component has small order in the chain of $S$.
 The last slot is contained in a late range of $S$, to which $w$ is
 not orthogonal because it has a non-zero component in that slot.
\item \emph{Split}: polynomials in $S$ imitate, up to an error
 proportional to $\tau$, every operator which acts as $A_-$ in the
 first slot, as $A_+$ in the last slot and as $0$ in all other slots.
 Here $A_-$ and $A_+$ are arbitrary polynomials in $t$ without
 constant and linear term, of norm at most $1$, chosen independently
 of each other.
\end{itemize}
Reach makes vectors communicate from one end of $K^D$ to the other.
Split answers the first of our two questions: although $S$ couples
all the slots, polynomials in $S$ can still treat the two end slots
separately. The separation is only approximate, and it cannot be
exact (Remark~\ref{rem:exact-split}).

\smallskip\noindent
\emph{How the two end slots are told apart.} Polynomials in $x$ act
in the same way in every slot. The model for an operator which
distinguishes the end slots is
\[
 Z=x(E_+-E_-),
\]
where $E_-$ and $E_+$ are the orthogonal projections onto the first
and the last slot: $Z$ acts as $-t$ in the first slot, as $+t$ in the
last slot and as $0$ in between. A sign alone does not separate the
two slots, but two quadratic expressions do: since
$Z^2=x^2(E_++E_-)$ and $xZ=x^2(E_+-E_-)$,
\[
 \tfrac12\bigl(Z^2+xZ\bigr)=x^2E_+ ,\qquad
 \tfrac12\bigl(Z^2-xZ\bigr)=x^2E_- .
\]
The step therefore constructs, together with $S$, an auxiliary
operator $y$ on $K^D$ which is within $2\tau$ of $Z$ and which
\emph{is a polynomial in} $S$: in fact $S^d=\varepsilon y$ for a small
number $\varepsilon>0$. Then $W_\pm=\frac12(y^2\pm Sy)$ are
polynomials in $S$ which act, up to a multiple of $\tau$, as $t^2$ in
one end slot and as $0$ in all other slots, and multiplying them by
further polynomials in $S$ gives Split. The factor $t^2$ which appears
here is the reason why, in this construction, everything takes place
among the polynomials without constant and linear term.

\smallskip\noindent
\emph{How $y$ and $S$ are found.} The operator $y$ acts in slot $j$
as a multiple $u_jt$ of $t$, with $u_0=-1$ in the first slot,
$u_{D-1}=1$ in the last slot and small complex numbers $u_j$, the
\emph{multipliers}, in the interior slots; in addition it pushes every
slot into the next one with the small weight $\tau$. It commutes with
$x$. If $e$ is a cyclic vector of $t$ and $[e]_0$ denotes the vector
$e$ placed in the first slot, the vectors $x^iy^j[e]_0$ form a grid
with $d$ rows and $D$ columns, on which $x$ moves one step up and $y$
one step to the right (Figure~\ref{fig:step}). The operator $S$
follows $x$ up each column and then jumps, with the small weight
$\varepsilon$, to the bottom of the next column; this joins the
columns into one chain, and $d$ steps of $S$ amount to one step of
$\varepsilon y$.

For this to work, the grid must end exactly after $D$ columns: one
needs $y^D=0$. The operator $y$ is nilpotent whatever the multipliers
are, but its order of nilpotency is $D$ if and only if
\[
 \prod_{j=0}^{D-1}(1-u_jz)\equiv1\pmod{z^d}
\]
(Lemma~\ref{lem:grid-criterion}). In this congruence the many small
multipliers of the interior slots have to compensate the two factors
$(1+z)(1-z)=1-z^2$ contributed by the ends. Such multipliers exist
(Lemma~\ref{lem:multipliers}). For $d\le2$ they can be taken to be
zero; for $d\ge3$ they cannot all be real, and the smaller they are
required to be, the more of them are needed. The cases $d=1$, $2$ and
$3$ are worked out by hand in Examples~\ref{ex:step-d1},
\ref{ex:step-d2} and~\ref{ex:step-d3}.

\subsection{The tower}
The step is now iterated. Starting from a block $(K_0,t_0)$ we obtain
blocks $(K_n,t_n)$ with $K_n=K_{n-1}^{D_n}$ and
$\norm{t_n-t_{n-1}\otimes I_{D_n}}\le\tau_n$, where
$\sum_n\tau_n<\infty$. The old space is embedded in the new one by
\[
 \iota_n:K_{n-1}\to K_n,\qquad
 \iota_nb=\Bigl(\frac b{\sqrt2},0,\dots,0,\frac b{\sqrt2}\Bigr).
\]
This is the decisive choice: every old vector acquires equal
components in the first and last slots. For a pair of old unit
vectors, the first slot gives the starting vector small order, and
the last slot makes the test vector non-orthogonal to a late range.
Consequently Reach at level $n$ applies to \emph{every} pair of unit
vectors of $K_{n-1}$. The
invariant subspaces of $t_{n-1}$, which prevent some pairs of vectors
of $K_{n-1}$ from being paired by polynomials in $t_{n-1}$, are no
obstacle for polynomials in $t_n$.

With these embeddings $K_0\subset K_1\subset K_2\subset\cdots$, and
$\HH$ is defined as the completion of the union. Each $t_n$ acts on
$\HH$ through its \emph{amplification} $\widehat t_n$, which is $t_n$
in every one of the infinitely many copies of $K_n$ in $\HH$; this is
very different from extending $t_n$ by zero. The operators
$\widehat t_n$ converge in norm to an operator $T$.

One principle governs all the estimates. At each stage the size
$\tau_{n+1}$ of the next perturbation is chosen \emph{after} the
block $t_n$ is known, and small compared with everything constructed
so far. Nothing is known about the size of the constants attached to
$t_n$, such as the lower bound $\mu_n$ in Reach, and nothing needs to
be known. The properties of the sequence of blocks which are used
afterwards are collected in the definition of a \emph{tower}
(Definition~\ref{def:tower}).

\subsection{The limit: two scales}\label{sec:outline-limit}
We come to the second question. Let $\xi,\zeta\in\HH$ be unit
vectors; we want a polynomial $q$ with $\re\ip{q(T)\xi}{\zeta}>0$.
The obvious attempt is to approximate $\xi$ and $\zeta$ by their
orthogonal projections $a$ and $b$ on some $K_{n-1}$, to apply Reach
at level $n$ to the pair $(a,b)$, and to transfer the resulting
polynomial from $t_n$ to $T$. This does not work as it stands, for a
quantitative reason. Reach pairs $a$ with $b$ with the lower bound
$\mu_n$, and passing from $a$ and $b$ to $\xi$ and $\zeta$ costs an
error which is governed by the approximation errors at that level.
Even in the most favourable form of this argument, the product of the
two approximation errors would have to be small compared with $\mu_n$
(Remark~\ref{rem:leaves}). But $\mu_n$ changes with $n$, it may tend
to $0$ very quickly, and nothing relates it to the speed at which the
projections of two arbitrary vectors converge. So the estimate
obtained in this way need not give a positive pairing.

The way out is to use two levels at once.
\begin{itemize}[itemsep=2pt,topsep=4pt]
\item \emph{A coarse level $n$.} Fix $n$ so that $a$ and $b$
 approximate $\xi$ and $\zeta$ only to within $\frac18$. From now on
 $n$, and with it $\mu_n$, is fixed.
\item \emph{A fine level $N$.} Look at the two vectors from a much
 later level $N$, where their projections $v,w\in K_N$ approximate
 them as well as we wish.
\end{itemize}
The space $K_N$ contains $2^{N-n}$ mutually orthogonal copies of
$K_n$, called \emph{leaves}: they are obtained by choosing the first
or the last slot at each of the levels $n+1,\dots,N$
(Figure~\ref{fig:leaves}). The old vectors $a$ and $b$ have the same
component in every leaf. An averaging argument shows that in at least
half of the leaves the components of $v$ and $w$ are close to those of
$a$ and $b$, close enough for Reach at level $n$ to apply. So in each
of these \emph{good} leaves there is a polynomial $A_s$ in $t_n$ which
pairs the components of $v$ and $w$ in that leaf with the lower bound
$\mu_n$.

The operators $A_s$ depend on the leaf, and this is where Split
enters. Applied once at each of the levels $n+1,\dots,N$, it replaces
the $2^{N-n}$ separately chosen operators by a single polynomial in
$t_N$. Two different mechanisms keep the balance positive, whatever
$N$ is. The gains of the good leaves are \emph{averaged}, so that at
least $\mu_n/2$ survives. The errors of Split at a given level sit in
orthogonal slots, so that they combine as a \emph{maximum} and not as
a sum: one pays once per level, not once per leaf, and the choice of
the parameters keeps the total below $\mu_n/4$. Finally the polynomial
is transferred from $t_N$ to $T$, and $N$ is taken so large that the
remaining approximation error is smaller than what is left of the
gain. The result is a polynomial $q$, depending on $\xi$, $\zeta$ and
$N$, with $\re\ip{q(T)\xi}{\zeta}>0$ (Theorem~\ref{thm:tower}).

\subsection{Logical structure}
The proof is organised in layers, each of which uses the previous
ones only through the statements listed here.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}llp{0.5\textwidth}@{}}
\hline
section & main statement & what it provides\\
\hline
\S\ref{sec:blocks} & Lemmas~\ref{lem:chain}, \ref{lem:poly} &
 invariant subspaces of a block; polynomial calculus with the
 coefficient bound $L(t)$\\
\S\ref{sec:multipliers} & Lemma~\ref{lem:multipliers} &
 multipliers satisfying the congruence\\
\S\ref{sec:step} & Proposition~\ref{prop:step} &
 the step: Near, Reach and Split\\
\S\ref{sec:tower} & Proposition~\ref{prop:existence} &
 towers exist; the limit space $\HH$ and the limit operator $T$\\
\S\ref{sec:limit} & Theorem~\ref{thm:tower} &
 $T$ has no non-trivial closed invariant subspace\\
\S\ref{sec:quasinilpotent} & Theorem~\ref{thm:quasinilpotent} &
 $T$ is quasinilpotent; proof of Theorem~\ref{thm:main}\\
\hline
\end{tabular}
\end{center}

\section{Blocks}\label{sec:blocks}

The building bricks of the construction are finite-dimensional
nilpotent operators with a cyclic vector. This section fixes the
terminology and proves the two elementary facts about them which are
used later: the description of their invariant subspaces
(Lemma~\ref{lem:chain}) and a uniform estimate for the polynomials
which represent certain operators (Lemma~\ref{lem:poly}).

\subsection{Blocks and their chains}

\begin{definition}[Block]\label{def:block}
A \emph{block} is a pair $(K,t)$ consisting of a complex Hilbert space
$K$ of finite dimension $d\ge1$ and a nilpotent operator $t\in\BB(K)$
which has a cyclic vector; that is, there is a vector $e\in K$ such
that the vectors $t^ke$, $k\ge0$, span $K$. The dimension $d$ is
called the \emph{size} of the block.
\end{definition}

Let $(K,t)$ be a block of size $d$ with cyclic vector $e$, and let
$d'\ge1$ be the least integer with $t^{d'}e=0$; it exists because $t$
is nilpotent. The vectors $e,te,\dots,t^{d'-1}e$ span $K$, and they
are linearly independent: if $\sum_{k<d'}c_kt^ke=0$ and $k_0$ were the
least index with $c_{k_0}\ne0$, applying $t^{d'-1-k_0}$ would give
$c_{k_0}t^{d'-1}e=0$, which is impossible because $t^{d'-1}e\ne0$:
for $d'\ge2$ this is the minimality of $d'$, and for $d'=1$ it says
that $e\ne0$, which holds because the vectors $t^ke$ span the non-zero
space $K$. Hence $d'=d$, and
\begin{equation}\label{eq:block-basis}
 e,\ te,\ \dots,\ t^{d-1}e\quad\text{is a basis of }K,
 \qquad\text{and}\qquad t^d=0 .
\end{equation}
In this basis $t$ maps each basis vector to the next one and the last
one to $0$, so that its matrix is
\[
 \begin{pmatrix}
  0&&&&\\
  1&0&&&\\
  &1&0&&\\
  &&\ddots&\ddots&\\
  &&&1&0
 \end{pmatrix},
\]
a single Jordan cell. Conversely, every operator which has this matrix
with respect to some basis of $K$ gives a block. It is essential to
realise that the basis \eqref{eq:block-basis} need \emph{not} be
orthonormal: a block is an operator on a Hilbert space, and its norm,
as well as the other quantities attached to it below, depends on the
block and not only on its size. Nothing in the construction requires
any control of the angles between the vectors $t^ke$.

\begin{example}\label{ex:blocks}
(a) Let $K=\CC^d$ with its standard orthonormal basis
$e_0,\dots,e_{d-1}$, let $0<\theta\le1$, and let
$te_i=\theta e_{i+1}$ for $i<d-1$ and $te_{d-1}=0$. Then $(\CC^d,t)$
is a block with cyclic vector $e_0$, and $\norm t=\theta$ if $d\ge2$.
We call $t$ \emph{$\theta$ times the forward shift} of $\CC^d$.

(b) On $K=\CC^2$ let
$t=\frac12\bigl(\begin{smallmatrix}1&1\\-1&-1\end{smallmatrix}\bigr)$.
Writing $t(a,b)=(a+b)(1,-1)/2$ shows that $t^2=0$.
Also $\norm{t(a,b)}=|a+b|/\sqrt2\le(|a|^2+|b|^2)^{1/2}$, with
equality at $(1,1)$, so $\norm t=1$. The vector $e=(1,0)$ is cyclic, since
$te=\frac12(1,-1)$ is not a multiple of $e$. So $(\CC^2,t)$ is a block
of size $2$; the basis $e,te$ is not orthogonal.

(c) For $d=1$ the only block is $(K,0)$ with $\dim K=1$. The
construction of the operator $T$ will start from this block.
\end{example}

\begin{lemma}[The chain]\label{lem:chain}
Let $(K,t)$ be a block of size $d$ with cyclic vector $e$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\ran t^k=\spn\{t^je:k\le j<d\}=\ker t^{d-k}$ for $0\le k\le d$.
 In particular $\dim\ran t^k=d-k$.
\item Every $v\ne0$ lies in $\ran t^k\setminus\ran t^{k+1}$ for exactly one
 $k\in\{0,\dots,d-1\}$, called the \emph{order} of $v$, and then
 \[
  \{t^jp(t)v:p\in\CC[z]\}=\ran t^{k+j}\qquad(j\ge0).
 \]
\item The invariant subspaces of $t$ are precisely the $d+1$ spaces
 $\ran t^k$, $0\le k\le d$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The operator $t^k$ maps the basis vectors $t^je$ with
$0\le j<d-k$ onto the vectors $t^je$ with $k\le j<d$, and the
remaining basis vectors to $0$. This gives the first equality, and
$\dim\ran t^k=d-k$. Since $t^{d-k}t^k=t^d=0$, we have
$\ran t^k\subset\ker t^{d-k}$. By the rank formula,
$\dim\ker t^{d-k}=d-\dim\ran t^{d-k}=d-k$. The two spaces have the
same dimension, so they coincide.

(b) By (a) the spaces $\ran t^k$ decrease strictly from $K$ (for
$k=0$) to $0$ (for $k=d$), so $k$ exists and is unique. Expand
$v=\sum_{j<d}c_jt^je$ in the basis \eqref{eq:block-basis}. By (a),
$v\in\ran t^k\setminus\ran t^{k+1}$ means that $c_j=0$ for $j<k$ and
$c_k\ne0$. Hence
\[
 v=t^kh_v(t)e,\qquad h_v(z)=\sum_{j=k}^{d-1}c_jz^{j-k},\qquad
 h_v(0)=c_k\ne0 .
\]
Since $h_v(0)=c_k$, we can write $h_v(z)=c_k\bigl(1-zr(z)\bigr)$ for
a polynomial $r$. The operator $tr(t)$ is nilpotent, because
$(tr(t))^d=t^dr(t)^d=0$, and therefore
\[
 \bigl(I-tr(t)\bigr)\sum_{i=0}^{d-1}\bigl(tr(t)\bigr)^i
 =I-\bigl(tr(t)\bigr)^d=I .
\]
So the operator $h_v(t)=c_k(I-tr(t))$ is invertible, and its inverse
$c_k^{-1}\sum_{i<d}(tr(t))^i$ is again a polynomial in $t$.
Consequently the sets $\{p(t)v\}$ and $\{p(t)t^ke\}$, with $p$
ranging over all polynomials, coincide: each of the vectors $v$ and
$t^ke$ is obtained from the other by applying a polynomial in $t$. The
second set is $\spn\{t^je:j\ge k\}=\ran t^k$. This is the case $j=0$
of the claim, and applying $t^j$ to both sides gives the general case.

(c) Each $\ran t^k$ is invariant under $t$. Conversely, let $M\ne0$ be
an invariant subspace, and let $v\in M$ be a non-zero vector whose
order $k$ is as small as possible. Every non-zero vector of $M$ has
order at least $k$, so $M\subset\ran t^k$. On the other hand $M$
contains $p(t)v$ for every polynomial $p$, and these vectors fill
$\ran t^k$ by (b). Hence $M=\ran t^k$.
\end{proof}

Part~(b) specifies which orders a polynomial can reach: from a vector of order $k$
one reaches exactly the vectors of $\ran t^k$, and with polynomials
divisible by $z^j$ exactly those of $\ran t^{k+j}$. For example, for
the forward shift of $\CC^3$ (Example~\ref{ex:blocks}(a) with
$\theta=1$) the vector $v=(0,2,5)$ has order $1$, the vectors $p(t)v$
fill $\ran t=\spn\{e_1,e_2\}$, and the vectors $t^2p(t)v$ are all
zero, since $\ran t^3=0$.

\subsection{The ideal \texorpdfstring{$\II(t)$}{I(t)} and the constant
 \texorpdfstring{$L(t)$}{L(t)}}
Let $(K,t)$ be a block of size $d$. We write
\[
 \CC[t]=\{p(t):p\in\CC[z]\}=\spn\{I,t,\dots,t^{d-1}\}
\]
for the set of all polynomials in $t$; it is a commutative algebra of
operators on $K$. The construction uses only the polynomials in $t$
without constant and linear term, and among them those of norm at most
$1$:
\[
 \II(t)=\{t^2p(t):p\in\CC[z]\}=\spn\{t^2,\dots,t^{d-1}\},\qquad
 \II_1(t)=\{A\in\II(t):\norm A\le1\}.
\]
The set $\II(t)$ is a linear subspace of $\CC[t]$, and it is an
\emph{ideal}: the product of an element of $\II(t)$ with any
polynomial in $t$ lies again in $\II(t)$. The set $\II_1(t)$ is its
unit ball for the operator norm. (The reason for working with
$\II(t)$ rather than with $\CC[t]$ is explained in
Remark~\ref{rem:square}.) Note that $\II(t)=0$ when $d\le2$.

The operators $I,t,\dots,t^{d-1}$ are linearly independent, because
their values at $e$ are, by \eqref{eq:block-basis}. Hence every
$A\in\II(t)$ has a unique representation
\begin{equation}\label{eq:canonical}
 A=q_A(t),\qquad q_A(z)=\sum_{i=2}^{d-1}a_iz^i=z^2p_A(z),
 \qquad p_A(z)=\sum_{i=2}^{d-1}a_iz^{i-2}.
\end{equation}
We call $q_A$ and $p_A$ the \emph{canonical polynomials} of $A$. If
$d\le2$, then $A=0$ and $q_0=p_0=0$. The purpose of the canonical
polynomials is that they can be evaluated at operators other than
$t$: the operators $q_A(S)$, for the next block $S$, and $q_A(T)$, for
the limit operator $T$, are the means by which elements of $\II(t)$
are transported through the construction.

When an operator $A=\sum_ia_it^i$ has norm at most $1$, its
coefficients $a_i$ may nevertheless be very large; this happens when
the powers of $t$ are small (Example~\ref{ex:L}). We need a bound for
the coefficients. The map $A\mapsto\sum_{i=2}^{d-1}i\,|a_i|$ is a norm
on the finite-dimensional space $\II(t)$ and is therefore bounded on
the set $\II_1(t)$, by \ref{F:compact}. We define
\begin{equation}\label{eq:L}
 L(t)=\max\Bigl\{1,\ \sup_{A\in\II_1(t)}\sum_{i=2}^{d-1}i\,|a_i|\Bigr\}
 <\infty .
\end{equation}
No quantitative bound on $L(t)$ is needed: in the construction, the
next perturbation is chosen after this number is known. (A bound in
terms of a cyclic basis is given in Appendix~\ref{app:L}.) When
$d\le2$ the ideal is zero and $L(t)=1$.

\begin{lemma}[Polynomial calculus on contractions]\label{lem:poly}
Let $(K,t)$ be a block, $L=L(t)$, and $A\in\II_1(t)$, with canonical
polynomials $q_A$ and $p_A$. For all contractions $X,Y$ on a common
Hilbert space,
\[
 \norm{p_A(X)}\le L,\qquad
 \norm{p_A(X)-p_A(Y)}\le L\norm{X-Y},\qquad
 \norm{q_A(X)-q_A(Y)}\le L\norm{X-Y}.
\]
No commutation between $X$ and $Y$ is assumed.
\end{lemma}
\begin{proof}
Since $\norm{X^k}\le1$ for all $k$, we have
$\norm{p_A(X)}\le\sum_i|a_i|\le\sum_ii\,|a_i|\le L$. By
\ref{F:telescope}, $\norm{X^k-Y^k}\le k\norm{X-Y}$ for $k\ge1$, and
therefore
\[
 \norm{p_A(X)-p_A(Y)}\le\sum_{i=2}^{d-1}|a_i|\,(i-2)\norm{X-Y},
 \qquad
 \norm{q_A(X)-q_A(Y)}\le\sum_{i=2}^{d-1}|a_i|\,i\,\norm{X-Y}.
\]
Both sums are at most $L\norm{X-Y}$ by \eqref{eq:L}.
\end{proof}

\begin{example}[A small shift weight can make $L(t)$ large]
\label{ex:L}
Let $d\ge3$ and $0<\theta\le1$, and let $t$ be $\theta$ times the
forward shift of $\CC^d$, as in Example~\ref{ex:blocks}(a). The
operator $A=\theta^{-(d-1)}t^{d-1}$ maps $e_0$ to $e_{d-1}$ and the
other basis vectors to $0$; it has norm $1$, so it belongs to
$\II_1(t)$, and its canonical polynomial is
$q_A(z)=\theta^{-(d-1)}z^{d-1}$. Hence
\[
 L(t)\ \ge\ (d-1)\,\theta^{-(d-1)} .
\]
For $d=3$ we have $\II(t)=\{a_2t^2:a_2\in\CC\}$ and
$\norm{a_2t^2}=|a_2|\theta^2$, so that $L(t)=2\theta^{-2}$ exactly.
Even with $d\ge3$ fixed, the lower bound tends to infinity as
$\theta\downarrow0$. Thus no bound in terms of the dimension alone
can hold for all contractive blocks of that size.

The case $d=3$ also illustrates the comparison with \cite{CL} made in
Section~\ref{sec:about}: the weight of $a_2$ in
$L_{\mathrm{CL}}(t)$ is $1$, so that
$L_{\mathrm{CL}}(t)=\theta^{-2}$. For $0<\theta<1$ the two stated
bounds for the error of Split are therefore $24\theta^{-2}\tau$ in
\cite{CL} and $36\theta^{-2}\tau$ here. These are upper bounds; the
calculation does not determine the actual error.
\end{example}

\section{Multipliers}\label{sec:multipliers}

This section requires only elementary polynomial algebra. It constructs the
complex numbers $u_j$ which enter the definition of the auxiliary
operator $y$ of the step, and whose role was sketched in
Section~\ref{sec:outline}: together with the two numbers $-1$ and
$+1$ which belong to the end slots, they have to satisfy
$\prod_j(1-u_jz)\equiv1\pmod{z^d}$. Since $(1+z)(1-z)=1-z^2$, this is
a condition on the product of $1-z^2$ with the factors $1-u_jz$ of the
interior slots.

\begin{lemma}[Multipliers]\label{lem:multipliers}
Let $d\ge1$ be an integer and let $0<\tau\le1$. There are an integer
$\nu\ge0$ and complex numbers $u_1,\dots,u_\nu$ with
\begin{equation}\label{eq:mult-bound}
 |u_j|\le\tau\qquad(1\le j\le \nu)
\end{equation}
such that
\begin{equation}\label{eq:congruence}
 (1-z^2)\prod_{j=1}^{\nu}(1-u_jz)\equiv1\pmod{z^d}.
\end{equation}
Moreover $\nu$ can be taken as large as we please: appending
multipliers equal to $0$ changes nothing.
\end{lemma}

The idea of the proof is to remove the unwanted coefficients of the
polynomial $1-z^2$ one at a time, in increasing order of the degree.
A coefficient $c$ of $z^k$ is cancelled by multiplying by
\[
 \Bigl(1-\frac cm\,z^k\Bigr)^m=1-cz^k+(\text{terms of degree at least }2k),
\]
where the integer $m$ is so large that the polynomial
$1-\frac cmz^k$ is a product of factors $1-uz$ with $|u|\le\tau$. The
new terms of higher degree which are created in this way are dealt
with in the subsequent steps.

\begin{proof}
For $2\le k\le\max\{d,2\}$ we construct polynomials $P_k$ of the form
\[
 P_k(z)=(1-z^2)\prod_j(1-u_jz)\qquad\text{with finitely many factors,
 all }|u_j|\le\tau,
\]
such that $P_k\equiv1\pmod{z^k}$. We start with $P_2=1-z^2$, which has
no interior factors and satisfies $P_2\equiv1\pmod{z^2}$.

Suppose that $P_k$ has been constructed for some $k$ with
$2\le k<d$. Let $c\in\CC$ be the coefficient of $z^k$ in $P_k$, so
that $P_k\equiv1+cz^k\pmod{z^{k+1}}$. If $c=0$, put $P_{k+1}=P_k$.
Otherwise let $m$ be the least integer with $m\ge|c|\,\tau^{-k}$, and
choose a complex number $a$ with
\[
 a^k=\frac cm ;\qquad\text{then}\quad|a|=\Bigl(\frac{|c|}m\Bigr)^{1/k}\le\tau .
\]
Put
\[
 P_{k+1}(z)=P_k(z)\,\bigl(1-a^kz^k\bigr)^m .
\]
By the binomial formula,
$(1-a^kz^k)^m=1-ma^kz^k+\cdots=1-cz^k+\cdots$, where the dots stand
for terms of degree at least $2k$. As $2k\ge k+1$, we get
\[
 P_{k+1}\equiv(1+cz^k)(1-cz^k)=1-c^2z^{2k}\equiv1\pmod{z^{k+1}}.
\]
It remains to see that $P_{k+1}$ has the required form. Let
$\omega=e^{2\pi i/k}$. The numbers $1,\omega,\dots,\omega^{k-1}$ are
the $k$ roots of the polynomial $1-w^k$, so that
\[
 1-w^k=\prod_{r=0}^{k-1}(1-\omega^rw) ;
\]
indeed, both sides are polynomials of degree $k$ in $w$ with the same
$k$ roots $\omega^{-r}$ and the same constant term $1$. Substituting
$w=az$ gives
\[
 1-a^kz^k=\prod_{r=0}^{k-1}\bigl(1-a\omega^rz\bigr),
\]
a product of $k$ factors $1-uz$ with $|u|=|a|\le\tau$. Thus $P_{k+1}$
is $P_k$ times $km$ such factors.

If $d\le2$, the polynomial $P_2$ satisfies \eqref{eq:congruence}, with
$\nu=0$; if $d\ge3$, the polynomial $P_d$ does. Finally, the number of
factors can be increased at will by appending factors with $u_j=0$,
which are equal to $1$.
\end{proof}

Only the statement of the lemma is used in the construction. The
following example and remark describe the multipliers in the first
cases; the bound \eqref{eq:n-lower} will be used once, to interpret
the numerical example in Section~\ref{sec:tower}.

\begin{example}[The first cases]\label{ex:multipliers}
\emph{$d=1$ or $d=2$.} No multiplier is needed: $1-z^2\equiv1$ modulo
$z$ and modulo $z^2$.

\emph{$d=3$.} The coefficient of $z^2$ in $P_2=1-z^2$ is $c=-1$. The
proof takes $m=\lceil\tau^{-2}\rceil$ and $a=i/\sqrt m$, and, since
$\omega=-1$ for $k=2$, it produces the multipliers $i/\sqrt m$ and
$-i/\sqrt m$, each $m$ times:
\[
 P_3(z)=(1-z^2)\Bigl(1-\frac{iz}{\sqrt m}\Bigr)^{m}\Bigl(1+\frac{iz}{\sqrt m}\Bigr)^{m}
 =(1-z^2)\Bigl(1+\frac{z^2}m\Bigr)^{m}\equiv1\pmod{z^3}.
\]
For instance, for $\tau=\frac12$ we get $m=4$, the eight multipliers
$\pm\frac i2$ (four of each sign), and
$P_3(z)=(1-z^2)(1+\frac{z^2}4)^4=1-\frac58z^4+\cdots$.

\emph{$d=4$.} The polynomial $P_3$ contains only even powers of $z$,
so its coefficient of $z^3$ vanishes and $P_4=P_3$.

\emph{$d=5$.} Now the coefficient $c=-\frac{m+1}{2m}$ of $z^4$ in
$P_4=(1-z^2)(1+\frac{z^2}m)^m$ has to be cancelled. This requires
$4m'$ further multipliers in this construction: $a,ia,-a,-ia$ (each $m'$ times), where
$m'=\lceil|c|\tau^{-4}\rceil$ and $a^4=c/m'$.
\end{example}

\begin{remark}[The multipliers cannot all be real]\label{rem:complex}
Let $d\ge3$ and let $u_1,\ldots,u_\nu$ be the interior multipliers in
\eqref{eq:congruence}. Include the two end values by writing
$u_0=-1$ and $u_{\nu+1}=1$. In
$P(z)=\prod_{j=0}^{\nu+1}(1-u_jz)$ the coefficients of $z$ and $z^2$
are zero, since $P(z)\equiv1\pmod{z^d}$. These coefficients are,
respectively, $-\sum_{j=0}^{\nu+1}u_j$ and
$\sum_{0\le i<j\le \nu+1}u_i u_j$. Consequently
\[
 \sum_{j=0}^{\nu+1}u_j^2
 =\left(\sum_{j=0}^{\nu+1}u_j\right)^2
    -2\sum_{0\le i<j\le \nu+1}u_i u_j=0 .
\]
The two end values sum to zero, whereas their squares sum to $2$.
Removing their contributions therefore gives
\[
 \sum_{j=1}^{\nu}u_j=0,\qquad \sum_{j=1}^{\nu}u_j^2=-2 .
\]
These are ordinary complex squares, not squared moduli. In particular,
the interior multipliers cannot all be real. Applying the triangle
inequality and the bound $|u_j|\le\tau$ for $1\le j\le \nu$ gives
\begin{equation}\label{eq:n-lower}
 2=\left|\sum_{j=1}^{\nu}u_j^2\right|
 \le\sum_{j=1}^{\nu}|u_j|^2\le \nu\tau^2,
 \qquad \nu\ge2\tau^{-2}\quad(d\ge3).
\end{equation}
\end{remark}

The estimate \eqref{eq:n-lower} is sharp, up to rounding, for $d=3$ and
$d=4$. In general the number of multipliers which are needed grows
like $\tau^{-r}$ as $\tau\to0$, where $r$ is the largest even integer
less than $d$; see Proposition~\ref{prop:count}.

\section{The step: coupling copies of a block}\label{sec:step}

This section contains the heart of the construction. Given a block
$(K,t)$ and a small number $\tau>0$, it produces a new block on the
orthogonal sum of many copies of $K$, within $\tau$ of the operator
which acts as $t$ in every copy, together with the two properties,
Reach and Split, on which the passage to the limit rests.

\subsection{Slots and notation for \texorpdfstring{$K^D$}{K\textasciicircum D}}
\label{sec:slots}
Let $K$ be a non-zero Hilbert space and $D\ge3$ an integer. The orthogonal sum
\[
 K^D=\underbrace{K\oplus K\oplus\cdots\oplus K}_{D\text{ copies}}
\]
consists of the families $v=(v_0,\dots,v_{D-1})$ with $v_j\in K$, with
the inner product $\ip vw=\sum_j\ip{v_j}{w_j}$; thus
$\norm v^2=\sum_j\norm{v_j}^2$. We call the $j$th copy of $K$
\emph{slot} $j$ and $v_j$ the component of $v$ in slot $j$. Note that
the slots are numbered from $0$ to $D-1$; slot $0$ is the
\emph{first} and slot $D-1$ the \emph{last} slot, and the others are
the \emph{interior} slots. For $b\in K$ we write
\[
 [b]_j=(0,\dots,0,b,0,\dots,0)\qquad(b\text{ in slot }j)
\]
for the vector with $b$ in slot $j$ and $0$ in all other slots, so
that $v=\sum_j[v_j]_j$ for every $v\in K^D$. A vector is
\emph{supported} in a set of slots if its components in all other
slots vanish.

\smallskip\noindent
\emph{Operators on $K^D$.} An operator $B$ on $K^D$ can be written as
a $D\times D$ matrix $(B_{ij})$ of operators on $K$, where
$(Bv)_i=\sum_jB_{ij}v_j$. For $A\in\BB(K)$ the operator
\[
 A\otimes I_D:\quad(v_0,\dots,v_{D-1})\longmapsto(Av_0,\dots,Av_{D-1})
\]
acts as $A$ in every slot; its matrix is diagonal, with all diagonal
entries equal to $A$. The notation comes from the identification of
$K^D$ with the tensor product $K\otimes\CC^D$, under which $[b]_j$
corresponds to $b\otimes e_j$; we shall use it only as a notation.
Recall that $I_D$ is the $D\times D$ identity matrix. By \ref{F:diag},
\begin{equation}\label{eq:amp-norm}
 \norm{A\otimes I_D}=\norm A,\qquad
 (A\otimes I_D)(B\otimes I_D)=AB\otimes I_D,\qquad
 (A\otimes I_D)^*=A^*\otimes I_D .
\end{equation}
The \emph{slot shift} is the operator on $K^D$ which moves every slot
into the next one and annihilates the last slot:
\[
 (v_0,v_1,\dots,v_{D-1})\longmapsto(0,v_0,v_1,\dots,v_{D-2}),
 \qquad\text{that is,}\quad[b]_j\mapsto[b]_{j+1}\ (j<D-1),\quad[b]_{D-1}\mapsto0 .
\]
Its norm is $1$ for $K\ne0$: its squared output norm is
$\sum_{j=0}^{D-2}\norm{v_j}^2\le\norm v^2$, with equality on any unit
vector in the first slot. All spaces $K$ used in a block are non-zero.

\smallskip\noindent
\emph{The two end slots.} Let
\[
 \iota_-,\iota_+:K\to K^D,\qquad\iota_-b=[b]_0,\qquad\iota_+b=[b]_{D-1},
\]
be the embeddings of $K$ onto the first and the last slot. They are
isometries, their adjoints are $\iota_-^*v=v_0$ and
$\iota_+^*v=v_{D-1}$, and
\[
 \iota_\pm^*\iota_\pm=I_K,\qquad\iota_\mp^*\iota_\pm=0,\qquad
 E_-=\iota_-\iota_-^*,\qquad E_+=\iota_+\iota_+^*,
\]
where $E_-$ and $E_+$ are the orthogonal projections of $K^D$ onto the
first and the last slot: $E_-v=[v_0]_0$ and $E_+v=[v_{D-1}]_{D-1}$.
For $A_-,A_+\in\BB(K)$ we write
\[
 A_-\oplus0\oplus\cdots\oplus0\oplus A_+
 =\iota_-A_-\iota_-^*+\iota_+A_+\iota_+^*:\quad
 v\longmapsto[A_-v_0]_0+[A_+v_{D-1}]_{D-1}
\]
for the operator which acts as $A_-$ in the first slot, as $A_+$ in
the last slot and as $0$ in the interior slots. By \ref{F:diag} its
norm is $\max\{\norm{A_-},\norm{A_+}\}$.

\smallskip\noindent
\emph{The diagonal embedding and the end maps.} Finally let
\[
 \iota=\tfrac1{\sqrt2}(\iota_-+\iota_+),\qquad
 V_-=\sqrt2\,\iota_-^*,\qquad V_+=\sqrt2\,\iota_+^*,
\]
that is,
\[
 \iota b=\Bigl(\frac b{\sqrt2},0,\dots,0,\frac b{\sqrt2}\Bigr),\qquad
 V_-v=\sqrt2\,v_0,\qquad V_+v=\sqrt2\,v_{D-1}.
\]
Then $\iota:K\to K^D$ is an isometry, because
$\norm{\iota b}^2=\frac12\norm b^2+\frac12\norm b^2$; the maps $V_\pm$
go from $K^D$ to $K$; and
\begin{equation}\label{eq:frame}
 V_\pm\iota=I_K,\qquad\norm{V_\pm}=\sqrt2,\qquad
 \tfrac12\bigl(\norm{V_-v}^2+\norm{V_+v}^2\bigr)
 =\norm{v_0}^2+\norm{v_{D-1}}^2\le\norm v^2,
\end{equation}
\begin{equation}\label{eq:intertwine}
 (A\otimes I_D)\iota=\iota A,\qquad
 \tfrac12\bigl(V_-^*A_-V_-+V_+^*A_+V_+\bigr)
 =A_-\oplus0\oplus\cdots\oplus0\oplus A_+ .
\end{equation}
All these relations are verified at once from the definitions; for the
last one note that $V_\pm^*=\sqrt2\,\iota_\pm$. In
Section~\ref{sec:tower} the isometry $\iota$ will be used to regard
$K$ as a subspace of $K^D$. The factor $\sqrt2$ in $V_\pm$ is there to
make $V_\pm$ the identity on that subspace: $V_-$ and $V_+$ recover
$b$ from the first and from the last slot of $\iota b$, respectively.

\subsection{The statement}

\begin{proposition}[The step]\label{prop:step}
Let $(K,t)$ be a block of size $d$, let $L=L(t)$ be the constant
defined in \eqref{eq:L}, and let $\tau>0$ satisfy $\norm t+\tau\le1$.
There are an integer $D\ge2d+1$, an operator $S$ on $K^D$ such that
$(K^D,S)$ is a block, and a number $\mu>0$ with the following
properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{Near.} $\norm{S-t\otimes I_D}\le\tau$; consequently
 $\norm S\le1$.
\item \emph{Reach.} If $v,w\in K^D$ satisfy $\norm v,\norm w\le2$ and
 $\norm{V_-v},\norm{V_+w}\ge\frac12$, then some $A\in\II_1(S)$ has
 $\re\ip{Av}{w}\ge\mu$.
\item \emph{Split.} For all $A_-,A_+\in\II_1(t)$ some $G\in\II_1(S)$
 has
 \[
  \norm{G-(A_-\oplus0\oplus\cdots\oplus0\oplus A_+)}\le18L\tau .
 \]
\end{enumerate}
\end{proposition}

Let us spell out what the three properties say. Recall that
$\II_1(S)$ is the set of operators $q(S)$ of norm at most $1$ with
$q$ a polynomial divisible by $z^2$.

\emph{Near} says that the new block is a perturbation of size $\tau$
of $D$ independent copies of the old one.

In \emph{Reach}, the hypothesis $\norm{V_-v}\ge\frac12$ means that the
component of $v$ in the first slot has norm at least $1/(2\sqrt2)$,
and $\norm{V_+w}\ge\frac12$ means the same for the component of $w$
in the last slot. The conclusion is that a polynomial in $S$ of norm
at most $1$ pairs $v$ with $w$, with a lower bound $\mu$ which does
not depend on $v$ and $w$. The constants $2$ and $\frac12$ are a
convenient normalisation; they are the values which occur in the proof
of the tower theorem. The number $\mu$ depends on the block $(K,t)$,
on $\tau$ and on the choices made in the proof; it is obtained from a
compactness argument, and the proof gives no estimate for it. Note
that the conclusion is about the real part of the inner product: the
set $\II_1(S)$ is invariant under multiplication by complex numbers
of modulus $1$, so that it is the same to ask for
$|\ip{Av}{w}|\ge\mu$; but positive real parts, unlike lower bounds on moduli, survive averaging.

\emph{Split} says that the operator which acts as $A_-$ in the first
slot, as $A_+$ in the last slot and as $0$ in between is, up to the
error $18L\tau$, an element of $\II_1(S)$. The operators $A_-$ and
$A_+$ are arbitrary and unrelated. The error is proportional to
$\tau$, with a constant which depends only on the old block, so that
it can be made as small as we please by choosing $\tau$ small; the
price, when $d\ge3$, is that more slots are needed as $\tau$ decreases
(Remark~\ref{rem:complex}).

\subsection{The idea of the proof}\label{sec:design}
Put $x=t\otimes I_D$. We look for an operator $S$ close to $x$ such
that $(K^D,S)$ is a block and such that polynomials in $S$ can tell
the two end slots apart. Both requirements are met with the help of
an auxiliary operator $y$. This subsection explains where $y$ comes
from; the proofs begin in Section~\ref{sec:aux}.

\smallskip\noindent
\emph{From a commuting nilpotent to a block.} Let $e$ be a cyclic
vector of $t$, and suppose that we are given an operator $y$ on $K^D$
such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item $y$ commutes with $x$;
\item $y^D=0$;
\item the $dD$ vectors $g_{ij}=x^iy^j[e]_0$, where $0\le i<d$ and
 $0\le j<D$, form a basis of $K^D$.
\end{enumerate}
Arrange these vectors in a grid with $d$ rows and $D$ columns, as on
the right of Figure~\ref{fig:step}. Since $xy=yx$, $x^d=0$ and
$y^D=0$, the operator $x$ moves every vector of the grid one step up
and annihilates the top row, and $y$ moves every vector one step to
the right and annihilates the last column. Now let $S$ act as $x$
inside each column, and let it send the top of column $j$ to
$\varepsilon$ times the bottom of column $j+1$, where $\varepsilon>0$
is a small number. Then $S$ runs through the whole grid in a single
chain, so that $(K^D,S)$ is a block with cyclic vector $[e]_0$. The
difference $S-x$ is $\varepsilon$ times a fixed operator, and is
therefore small if $\varepsilon$ is. Finally, $d$ consecutive steps of
$S$ lead from any vector of the grid to $\varepsilon$ times its
right-hand neighbour, which means that
\[
 S^d=\varepsilon y .
\]
So $y$, and with it everything that is built from $S$ and $y$ by sums
and products, is a polynomial in $S$.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[>=stealth,font=\small]
\begin{scope}
 \draw (-0.42,-0.32) rectangle (0.42,0.32);
 \node at (0,0) {$K$};
 \node at (0,-0.62) {\scriptsize slot $0$};
 \draw[->] (-0.2,0.34) .. controls (-0.45,1.02) and (0.45,1.02) .. (0.2,0.34);
 \node at (0,1.08) {\scriptsize $-t$};

 \draw (1.13,-0.32) rectangle (1.97,0.32);
 \node at (1.55,0) {$K$};
 \node at (1.55,-0.62) {\scriptsize slot $1$};
 \draw[->] (1.35,0.34) .. controls (1.10,1.02) and (2.00,1.02) .. (1.75,0.34);
 \node at (1.55,1.08) {\scriptsize $u_1t$};

 \draw (2.68,-0.32) rectangle (3.52,0.32);
 \node at (3.10,0) {$K$};
 \node at (3.10,-0.62) {\scriptsize slot $2$};
 \draw[->] (2.90,0.34) .. controls (2.65,1.02) and (3.55,1.02) .. (3.30,0.34);
 \node at (3.10,1.08) {\scriptsize $u_2t$};

 \node at (4.45,0) {$\cdots$};

 \draw (5.38,-0.32) rectangle (6.22,0.32);
 \node at (5.8,0) {$K$};
 \node at (5.8,-0.62) {\scriptsize slot $D-1$};
 \draw[->] (5.6,0.34) .. controls (5.35,1.02) and (6.25,1.02) .. (6.0,0.34);
 \node at (5.8,1.08) {\scriptsize $+t$};

 \draw[->] (0.44,0) -- node[below]{\scriptsize$\tau$} (1.11,0);
 \draw[->] (1.99,0) -- node[below]{\scriptsize$\tau$} (2.66,0);
 \draw[->] (3.54,0) -- node[below]{\scriptsize$\tau$} (4.10,0);
 \draw[->] (4.80,0) -- node[below]{\scriptsize$\tau$} (5.36,0);

 \node at (2.9,-1.35) {the operator $y$ on $K^D$};
\end{scope}

\begin{scope}[xshift=8.4cm,yshift=-0.72cm]
 \foreach \j in {0,1,2,3}{
   \foreach \i in {0,1,2,3}{
     \fill (1.15*\j,0.6*\i) circle (1.4pt);
   }
   \foreach \i in {0,1,2}{
     \draw[->] (1.15*\j,0.6*\i+0.09) -- (1.15*\j,0.6*\i+0.51);
   }
   \node at (1.15*\j,-0.35) {\scriptsize $j=\j$};
 }
 \foreach \j in {0,1,2}{
   \draw[->,dashed] (1.15*\j+0.08,1.74) -- (1.15*\j+1.07,0.07);
 }
 \draw[->,dashed] (3.53,1.74) -- (3.95,1.03);
 \node at (4.35,0.9) {$\cdots$};
 \node at (0.72,1.22) {\scriptsize $\varepsilon$};
 \node[anchor=east] at (-0.18,0) {\scriptsize $i=0$};
 \node[anchor=east] at (-0.18,1.8) {\scriptsize $i=d-1$};
 \draw[->] (5.05,0.2) -- node[right]{\scriptsize $x$} (5.05,0.75);
 \draw[->] (5.05,0.2) -- node[below]{\scriptsize $y$} (5.7,0.2);
 \node at (2.4,-0.80) {the grid $g_{ij}=x^iy^j[e]_0$ and the path of $S$};
\end{scope}
\end{tikzpicture}
\caption{Left: the auxiliary operator $y$ acts in slot $j$ as $u_jt$,
where $u_0=-1$, $u_{D-1}=1$ and the other multipliers are small, and
it pushes every slot into the next one with weight $\tau$. Right: in
the grid basis $g_{ij}$ (drawn for $d=4$, with only the first columns
shown), $x=t\otimes I_D$ moves one step up and $y$ one step to the
right. The operator $S$ follows the solid arrows, and the dashed
arrows with weight $\varepsilon$; it runs through the whole grid in one
chain, and $d$ consecutive steps amount to $\varepsilon y$. The
columns of the grid are not the slots.}
\label{fig:step}
\end{figure}

A word of warning: the columns of the grid are not the slots of
$K^D$. The vector $g_{ij}$ will in general have non-zero components
in all the slots $0,1,\dots,j$.

\smallskip\noindent
\emph{The shape of $y$.} For Split we want $y$ to be close to
$Z=x(E_+-E_-)$, the operator which acts as $-t$ in the first slot, as
$+t$ in the last slot and as $0$ in the interior slots
(Section~\ref{sec:outline-step}). The operator $Z$ itself commutes
with $x$, but it violates (iii): it never moves $[e]_0$ out of the
first slot. We therefore add a small multiple of the slot shift, and
try
\[
 y_0=Z+\tau\cdot(\text{slot shift}).
\]
This operator commutes with $x$, and (iii) holds for it, because
$y_0^j[e]_0$ is $\tau^j[e]_j$ plus a vector supported in the earlier
slots. The difficulty is (ii). The operator $y_0$ is nilpotent, but
its order of nilpotency is in general larger than $D$, whereas the
grid has to end exactly after $D$ columns. Indeed, we shall see that
\[
 y_0^D=x^2y_0^{D-2} .
\]
If $d\le2$, then $x^2=0$ and $y_0^D=0$, as desired
(Examples~\ref{ex:step-d1} and~\ref{ex:step-d2}). If $d\ge3$, the
right-hand side does not vanish.

\smallskip\noindent
\emph{The multipliers.} Following \cite{CL}, we correct $y_0$ by
giving each interior slot $j$ the diagonal entry $u_jt$, where $u_j$
is a small complex number. With $u_0=-1$ and $u_{D-1}=1$ for the two
end slots, the operator becomes
\[
 (yv)_j=\tau v_{j-1}+u_jtv_j .
\]
Lemma~\ref{lem:grid-criterion} below shows that, whatever the numbers
$u_j$ are, (i) and (iii) hold, and that
\[
 y^D=0\quad\Longleftrightarrow\quad
 \prod_{j=0}^{D-1}(1-u_jz)\equiv1\pmod{z^d}.
\]
So the congruence of Section~\ref{sec:multipliers} is not an
ingenious sufficient condition: it is forced by the design, and one
discovers it by requiring that the bottom row of the grid end after
$D$ steps, $y^D[e]_0=0$, and comparing coefficients in the grid basis.
By Lemma~\ref{lem:multipliers} the congruence can be satisfied with
interior multipliers of modulus at most $\tau$, and then $y$ stays
within $2\tau$ of $Z$.

\subsection{The auxiliary operator}\label{sec:aux}
Throughout this subsection and the next one, $(K,t)$ is a block of
size $d$ with a cyclic vector $e$, $D\ge\max\{3,d\}$ is an integer,
$\tau>0$, and $x=t\otimes I_D$. Let $u_0,\dots,u_{D-1}$ be complex
numbers with
\[
 u_0=-1,\qquad u_{D-1}=1 ;
\]
the numbers $u_1,\dots,u_{D-2}$ are arbitrary for the moment. Define
the operator $y$ on $K^D$ by
\begin{equation}\label{eq:y-def}
 (yv)_j=\tau v_{j-1}+u_jtv_j\qquad(0\le j\le D-1),\qquad\text{where }v_{-1}=0 .
\end{equation}
In other words, the matrix of $y$ with respect to the slots is
\[
 y=\begin{pmatrix}
  -t&&&&\\
  \tau&u_1t&&&\\
  &\tau&u_2t&&\\
  &&\ddots&\ddots&\\
  &&&\tau&t
 \end{pmatrix},
\]
where $\tau$ stands for $\tau I_K$ and the entries which are not shown
are zero; see the left of Figure~\ref{fig:step}. Equivalently, for
$b\in K$,
\begin{equation}\label{eq:next-slot}
 y[b]_j=\tau[b]_{j+1}+[u_jtb]_j\quad(0\le j<D-1),\qquad
 y[b]_{D-1}=[tb]_{D-1} .
\end{equation}
We also put
\[
 g_{ij}=x^iy^j[e]_0\qquad(i,j\ge0),\qquad Z=x(E_+-E_-).
\]

\begin{lemma}[The auxiliary operator]\label{lem:grid-criterion}
With the notation just introduced, the following hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{Commutation.} $xy=yx$ and $x^d=0$. Consequently
 \begin{equation}\label{eq:grid-moves}
  xg_{ij}=g_{i+1,j},\qquad yg_{ij}=g_{i,j+1}\qquad(i,j\ge0),
  \qquad\text{and}\quad g_{ij}=0\ \text{ for }i\ge d .
 \end{equation}
\item \emph{The grid is a basis.} For $0\le i<d$ and $0\le j<D$,
 \begin{equation}\label{eq:grid-leading-slot}
  (g_{ij})_j=\tau^jt^ie,\qquad(g_{ij})_k=0\quad(k>j).
 \end{equation}
 Consequently the $dD$ vectors $g_{ij}$ with $0\le i<d$, $0\le j<D$
 form a basis of $K^D$.
\item \emph{The order of nilpotency.}
 \begin{equation}\label{eq:grid-congruence}
  y^D=0\quad\Longleftrightarrow\quad
  \prod_{j=0}^{D-1}(1-u_jz)\equiv1\pmod{z^d}.
 \end{equation}
 When these conditions hold, $g_{ij}=0$ for $j\ge D$.
\item \emph{Norms.} If $\norm t\le1$, $\tau\le1$ and $|u_j|\le\tau$
 for $0<j<D-1$, then
 \begin{equation}\label{eq:y-Z}
  \norm y\le\norm t+\tau\qquad\text{and}\qquad\norm{y-Z}\le2\tau .
 \end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Every entry of the matrix of $y$ commutes with $t$. Hence, for
$v\in K^D$,
\[
 (xyv)_j=t(\tau v_{j-1}+u_jtv_j)=\tau(tv_{j-1})+u_jt(tv_j)=(yxv)_j .
\]
Moreover $x^d=t^d\otimes I_D=0$ by \eqref{eq:amp-norm} and
\eqref{eq:block-basis}. The relations \eqref{eq:grid-moves} follow at
once from the definition of $g_{ij}$.

(b) We prove \eqref{eq:grid-leading-slot} for $i=0$ by induction on
$j$. For $j=0$ it holds because $g_{00}=[e]_0$. Suppose that it holds
for some $j<D-1$, and put $h=g_{0j}$. By \eqref{eq:y-def},
\[
 (g_{0,j+1})_k=(yh)_k=\tau h_{k-1}+u_kth_k .
\]
For $k>j+1$ both terms vanish, and for $k=j+1$ the second term
vanishes and the first is $\tau\cdot\tau^je$. This is
\eqref{eq:grid-leading-slot} for $j+1$. The case of general $i$
follows, because $x^i$ acts as $t^i$ in every slot.

Now suppose that some linear combination of the vectors $g_{ij}$ with
coefficients $c_{ij}$, not all zero, vanishes. Let $j$ be the largest
column index for which some $c_{ij}$ is not zero, and look at slot
$j$. By \eqref{eq:grid-leading-slot} the columns before $j$ contribute
nothing there, and column $j$ contributes
$\tau^j\sum_ic_{ij}t^ie$. So $\sum_{i<d}c_{ij}t^ie=0$, and all
$c_{ij}$ vanish, since $e,te,\dots,t^{d-1}e$ are linearly independent.
This is a contradiction. Hence the $dD$ vectors are linearly
independent, and as $dD=\dim K^D$ they form a basis.

(c) For $0\le j\le D$ let $F_j$ be the space of the vectors in $K^D$
which are supported in the slots $j,j+1,\dots,D-1$; that is,
\[
 F_j=\{v\in K^D:v_0=v_1=\dots=v_{j-1}=0\}.
\]
Thus $F_0=K^D$ and $F_D=0$. We claim that
\begin{equation}\label{eq:triangular}
 (y-u_jx)\,F_j\subset F_{j+1}\qquad(0\le j\le D-1).
\end{equation}
Let $v\in F_j$ and $w=(y-u_jx)v$. By \eqref{eq:y-def},
$w_k=\tau v_{k-1}+(u_k-u_j)tv_k$ for every $k$. If $k<j$, then
$v_{k-1}=v_k=0$ and so $w_k=0$. If $k=j$, then $v_{j-1}=0$ and
$u_k-u_j=0$, so again $w_j=0$. Hence $w\in F_{j+1}$.

Applying \eqref{eq:triangular} successively for $j=0,1,\dots,D-1$ we
see that the product of the $D$ operators $y-u_jx$ maps $F_0=K^D$ into
$F_D=0$. (The order of the factors is irrelevant, because they
commute.) Now we expand this product. Since $x$ and $y$ commute,
products of sums of the operators $x$ and $y$ are multiplied out
exactly like polynomials in two variables. The coefficient of
$x^ky^{D-k}$ in $\prod_j(y-u_jx)$ is obtained by choosing $-u_jx$ in
$k$ of the factors and $y$ in the others; it is therefore the same as
the coefficient $f_k$ of $z^k$ in $\prod_j(1-u_jz)$. So
\[
 0=\prod_{j=0}^{D-1}(y-u_jx)=\sum_{k=0}^{D}f_k\,x^ky^{D-k},
 \qquad\text{where}\quad\sum_{k=0}^Df_kz^k=\prod_{j=0}^{D-1}(1-u_jz).
\]
Here $f_0=1$, and $x^k=0$ for $k\ge d$. Hence
\begin{equation}\label{eq:yD}
 y^D=-\sum_{k=1}^{d-1}f_k\,x^ky^{D-k} .
\end{equation}
The congruence in \eqref{eq:grid-congruence} says precisely that
$f_1=\dots=f_{d-1}=0$. If it holds, then $y^D=0$ by \eqref{eq:yD}.
Conversely, suppose that $y^D=0$, and apply \eqref{eq:yD} to the
vector $[e]_0$:
\[
 0=\sum_{k=1}^{d-1}f_k\,g_{k,D-k} .
\]
For $1\le k\le d-1$ we have $0\le k<d$ and $0\le D-k<D$, because
$D\ge d$. So the vectors $g_{k,D-k}$ are distinct members of the grid
basis of (b), and all the coefficients $f_k$ vanish. This proves
\eqref{eq:grid-congruence}. The last assertion of (c) is clear from
the definition of $g_{ij}$.

(d) Write $y=y_\dg+y_\sh$, where
\[
 (y_\dg v)_j=u_jtv_j,\qquad(y_\sh v)_j=\tau v_{j-1}
\]
are the diagonal part of $y$ and $\tau$ times the slot shift. By
\ref{F:diag}, $\norm{y_\dg}=\max_j|u_j|\norm t=\norm t$, since
$|u_0|=1$ and $|u_j|\le\tau\le1$ in the interior slots; and
$\norm{y_\sh}=\tau$. Hence $\norm y\le\norm t+\tau$. Similarly, $y-Z$ is the sum of $y_\sh$ and
of the operator which acts as $u_jt$ in each interior slot $j$ and as
$0$ in the two end slots; the latter has norm at most
$\tau\norm t\le\tau$ by \ref{F:diag}. Hence $\norm{y-Z}\le2\tau$.
\end{proof}

\begin{remark}[On the condition $y^D=0$]\label{rem:yD}
(1) The operator $y$ is nilpotent for every choice of the numbers
$u_j$. Indeed, \eqref{eq:yD} shows that $y^D=xB$ for an operator $B$
which is a polynomial in $x$ and $y$, so that
$y^{dD}=x^dB^d=0$. The point of part~(c) is the exact exponent $D$:
by (b), $y^{D-1}[e]_0=g_{0,D-1}\ne0$, so that under the congruence the
order of nilpotency of $y$ is exactly the number of slots.

(2) For the trial operator $y_0$ of Section~\ref{sec:design} all
interior multipliers are zero, and $\prod_j(1-u_jz)=1-z^2$. If
$d\ge3$, \eqref{eq:yD} reads $y_0^D=x^2y_0^{D-2}$, as announced, and
applying this to $[e]_0$ gives $y_0^D[e]_0=g_{2,D-2}\ne0$. If
$d\le2$, then $y_0^D=0$.
\end{remark}

\subsection{Joining the columns}\label{sec:joining}
We keep the notation of Section~\ref{sec:aux}. The multipliers used
in the step satisfy two conditions, a bound and the congruence:
\begin{equation}\label{eq:u}
 |u_j|\le\tau\quad(0<j<D-1),\qquad
 \prod_{j=0}^{D-1}(1-u_jz)\equiv1\pmod{z^d}.
\end{equation}
In this subsection only the congruence is used; the bound on the
interior multipliers enters later, through
Lemma~\ref{lem:grid-criterion}(d). So assume the congruence. By
Lemma~\ref{lem:grid-criterion}, $y^D=0$, the vectors $g_{ij}$ with
$0\le i<d$ and $0\le j<D$ form a basis of $K^D$, and on this basis
$x$ moves one step up and $y$ one step to the right:
\[
 xg_{ij}=g_{i+1,j},\qquad yg_{ij}=g_{i,j+1},\qquad
 \text{where }g_{ij}=0\text{ if }i=d\text{ or }j=D .
\]
Put $Q=dD=\dim K^D$. Let $R$ be the linear operator on $K^D$ which
joins the top of each column of the grid to the bottom of the next
column and vanishes on the rest of the basis:
\begin{equation}\label{eq:R}
 Rg_{d-1,j}=g_{0,j+1}\quad(0\le j<D),\qquad Rg_{ij}=0\quad(i<d-1).
\end{equation}

\begin{lemma}[The operator $S$]\label{lem:joining}
Assume the congruence in \eqref{eq:u}, let $\varepsilon>0$, and put
$S=x+\varepsilon R$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item On the grid basis,
 \begin{equation}\label{eq:S-grid}
  Sg_{ij}=g_{i+1,j}\quad(i<d-1),\qquad
  Sg_{d-1,j}=\varepsilon g_{0,j+1}.
 \end{equation}
\item For $0\le i<d$ and $0\le j<D$,
 \begin{equation}\label{eq:S-chain}
  S^{\,i+dj}[e]_0=\varepsilon^jg_{ij},
  \qquad\text{and}\qquad S^Q[e]_0=0 .
 \end{equation}
 Consequently $(K^D,S)$ is a block of size $Q$ with cyclic vector
 $[e]_0$.
\item $S^d=\varepsilon y$.
\item $\norm{S-x}=\varepsilon\norm R$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) This follows from \eqref{eq:R} and from $xg_{ij}=g_{i+1,j}$,
because $xg_{d-1,j}=g_{d,j}=0$ and $Rg_{ij}=0$ for $i<d-1$.

(b) We follow the vector $[e]_0=g_{00}$ under the powers of $S$. By
\eqref{eq:S-grid} it moves up the first column, then jumps to
$\varepsilon$ times the bottom of the second column, moves up the
second column, and so on:
\[
 g_{00}\mapsto g_{10}\mapsto\cdots\mapsto g_{d-1,0}\mapsto
 \varepsilon g_{01}\mapsto\varepsilon g_{11}\mapsto\cdots\mapsto
 \varepsilon g_{d-1,1}\mapsto\varepsilon^2g_{02}\mapsto\cdots .
\]
This is the first formula of \eqref{eq:S-chain}. The last vector of
the chain is $\varepsilon^{D-1}g_{d-1,D-1}$, and one more step gives
$\varepsilon^Dg_{0,D}=0$; this is the second formula. Thus the $Q$
vectors $S^k[e]_0$, $0\le k<Q$, are non-zero multiples of the $Q$
basis vectors $g_{ij}$. So they span $K^D$, and $S^Q$ annihilates all
of them. Hence $S$ is nilpotent with cyclic vector $[e]_0$.

(c) Starting from a basis vector $g_{ij}$, a string of $d$ consecutive
steps of $S$ consists of $d-1-i$ steps up to the top $g_{d-1,j}$ of
column $j$, one jump to $\varepsilon g_{0,j+1}$, and $i$ steps up in
column $j+1$. It therefore ends at $\varepsilon g_{i,j+1}$, which is
$\varepsilon yg_{ij}$; for $j=D-1$ both vectors are $0$. Since the
$g_{ij}$ form a basis, $S^d=\varepsilon y$.

(d) is the definition of $S$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:step}}
\label{sec:step-proof}

\begin{proof}[Proof of Proposition~\ref{prop:step}]
\emph{Step 1: the choices, and Near.}
Since $\norm t+\tau\le1$, we have $\tau\le1$. Apply
Lemma~\ref{lem:multipliers} with $d$ and $\tau$: it provides an
integer $\nu\ge2d-1$ and complex numbers $u_1,\dots,u_\nu$ of modulus at
most $\tau$ which satisfy \eqref{eq:congruence}. Put
\[
 D=\nu+2\ge2d+1,\qquad u_0=-1,\qquad u_{D-1}=1 .
\]
Thus there is one number $u_j$ for each of the $D$ slots,
$D\ge\max\{3,d\}$, and since $(1-u_0z)(1-u_{D-1}z)=1-z^2$, the
conditions \eqref{eq:u} hold. Fix a
cyclic vector $e$ of $t$, and let $x$, $y$, the grid basis $(g_{ij})$
and the operator $R$ be as in Sections~\ref{sec:aux}
and~\ref{sec:joining}. None of these objects involves $\varepsilon$.
So we may now fix a number $\varepsilon>0$ with
$\varepsilon\norm R\le\tau$, and put
\[
 S=x+\varepsilon R .
\]
By Lemma~\ref{lem:joining}, $(K^D,S)$ is a block of size $Q=dD$ with
cyclic vector $[e]_0$,
\begin{equation}\label{eq:root}
 S^d=\varepsilon y ,
\end{equation}
and $\norm{S-x}=\varepsilon\norm R\le\tau$. This is (a); it gives
$\norm S\le\norm x+\tau=\norm t+\tau\le1$ by \eqref{eq:amp-norm}. By
Lemma~\ref{lem:grid-criterion}(d), also
\begin{equation}\label{eq:y-contraction}
 \norm y\le\norm t+\tau\le1 .
\end{equation}

\smallskip\noindent
\emph{Step 2: Reach.}
We need two facts: a vector with a non-zero first-slot component has
order less than $d^2$ in the chain of $S$, and the last slot is
contained in $\ran S^{Q-d^2}$. To prove them, note that
$S^{d^2}=(S^d)^d=\varepsilon^dy^d$ by \eqref{eq:root}. Together with
Lemma~\ref{lem:chain}(a) for the block $(K^D,S)$ of size $Q$ this
gives
\begin{equation}\label{eq:reach-spaces}
 \ran S^{d^2}=\ran y^d,\qquad
 \ker y^d=\ker S^{d^2}=\ran S^{Q-d^2}.
\end{equation}
Two observations about $y^d$ are needed.
\begin{itemize}[itemsep=2pt,topsep=4pt]
\item \emph{Every vector in $\ran y^d$ vanishes in slot $0$.} Indeed
 $(yv)_0=-tv_0$ by \eqref{eq:y-def}, hence $(y^dv)_0=(-t)^dv_0=0$.
\item \emph{Every vector supported in slot $D-1$ lies in $\ker y^d$.}
 Indeed $y[b]_{D-1}=[tb]_{D-1}$ by \eqref{eq:next-slot}, hence
 $y^d[b]_{D-1}=[t^db]_{D-1}=0$.
\end{itemize}
Now let $v,w$ be as in (b), so that $v_0\ne0$ and $w_{D-1}\ne0$. By
the first observation and \eqref{eq:reach-spaces},
$v\notin\ran S^{d^2}$. So the order $k$ of $v$ with respect to the
block $(K^D,S)$ satisfies $k<d^2$. By Lemma~\ref{lem:chain}(b) with
$j=2$,
\[
 \{Av:A\in\II(S)\}=\ran S^{k+2}\supset\ran S^{d^2+1}
 \supset\ran S^{Q-d^2}\ni[w_{D-1}]_{D-1}.
\]
Here the first inclusion holds because $k+2\le d^2+1$; the second
because $Q-d^2\ge d^2+1$, that is, $dD\ge2d^2+1$, which follows from
$D\ge2d+1$; and the last relation is the second observation together
with \eqref{eq:reach-spaces}. Hence there is $A_0\in\II(S)$ with
$A_0v=[w_{D-1}]_{D-1}$, and then
\[
 \ip{A_0v}{w}=\ip{[w_{D-1}]_{D-1}}{w}=\norm{w_{D-1}}^2>0 .
\]
In particular $A_0\ne0$, and $A_0/\norm{A_0}\in\II_1(S)$ pairs $v$
with $w$ positively.

It remains to make the lower bound uniform. The set $\II_1(S)$ is a
closed and bounded subset of the finite-dimensional space $\II(S)$,
hence compact by \ref{F:compact}. So the function
\[
 \varphi(v,w)=\max_{A\in\II_1(S)}\re\ip{Av}{w}
\]
is well defined on $K^D\times K^D$, and we have just seen that it is
strictly positive at every pair $(v,w)$ as in (b). It is continuous:
for $A\in\II_1(S)$,
\[
 |\ip{Av}{w}-\ip{Av'}{w'}|=|\ip{A(v-v')}{w}+\ip{Av'}{w-w'}|
 \le\norm{v-v'}\norm w+\norm{v'}\norm{w-w'},
\]
and therefore
$|\varphi(v,w)-\varphi(v',w')|\le\norm{v-v'}\norm w+\norm{v'}\norm{w-w'}$.
The set of all pairs $(v,w)$ satisfying the hypotheses of (b) is a
closed and bounded subset of the finite-dimensional space
$K^D\times K^D$, hence compact; and it is non-empty, since it contains
$v=w=\iota b$ for any $b\in K$ with $\norm b=1$. Let $\mu$ be the
minimum of $\varphi$ on this set. Then $\mu>0$, and (b) holds.

\smallskip\noindent
\emph{Step 3: Split.}
Recall that $Z=x(E_+-E_-)$ is the operator acting as $-t$ in slot $0$,
as $t$ in slot $D-1$ and as $0$ in the interior slots, and that
$\norm{y-Z}\le2\tau$ by \eqref{eq:y-Z}.

The operator $x$ commutes with $E_+$ and $E_-$, and
$E_\pm^2=E_\pm$, $E_+E_-=E_-E_+=0$. Therefore
$Z^2=x^2(E_+-E_-)^2=x^2(E_++E_-)$ and $xZ=x^2(E_+-E_-)$, hence
\begin{equation}\label{eq:sign}
 \tfrac12\bigl(Z^2+xZ\bigr)=x^2E_+,\qquad
 \tfrac12\bigl(Z^2-xZ\bigr)=x^2E_- .
\end{equation}
This suggests replacing $Z$ by $y$ and $x$ by $S$, which are close to
them, and considering
\[
 W_\pm=\tfrac12\bigl(y^2\pm Sy\bigr)
 =\tfrac12\bigl(\varepsilon^{-2}S^{2d}\pm\varepsilon^{-1}S^{d+1}\bigr)
 \in\II(S),
\]
where we used \eqref{eq:root}. These are polynomials in $S$, and they
belong to $\II(S)$ because both exponents $2d$ and $d+1$ are at least
$2$. All of $S,x,y,Z$ are contractions: $\norm S\le1$ by (a),
$\norm x=\norm t\le1$ by \eqref{eq:amp-norm}, $\norm y\le1$ by
\eqref{eq:y-contraction}, and $\norm Z=\norm t\le1$ by \ref{F:diag}.
Hence
\begin{align*}
 \norm{y^2-Z^2}&=\norm{y(y-Z)+(y-Z)Z}\le2\norm{y-Z}\le4\tau,\\
 \norm{Sy-xZ}&=\norm{S(y-Z)+(S-x)Z}\le\norm{y-Z}+\norm{S-x}\le3\tau,
\end{align*}
by \eqref{eq:y-Z} and (a). With \eqref{eq:sign} this gives
\begin{equation}\label{eq:W}
 \norm{W_\pm-x^2E_\pm}\le\tfrac12(4\tau+3\tau)=\tfrac72\,\tau .
\end{equation}
Thus $W_-$ and $W_+$ are polynomials in $S$ which act, up to
$\frac72\tau$, as $t^2$ in the first, respectively the last, slot and
as $0$ in all other slots.

Now let $A_-,A_+\in\II_1(t)$, and let $p_-=p_{A_-}$ and $p_+=p_{A_+}$
be their canonical polynomials as in \eqref{eq:canonical}, so that
$A_\pm=p_\pm(t)t^2$. Put
\[
 G_0=p_-(S)W_-+p_+(S)W_+,\qquad
 C=A_-\oplus0\oplus\cdots\oplus0\oplus A_+ .
\]
The operator $G_0$ belongs to $\II(S)$, because $\II(S)$ is an ideal
of $\CC[S]$. Since $p_\pm(x)x^2=(p_\pm(t)t^2)\otimes I_D=A_\pm\otimes I_D$,
we can write $C=p_-(x)x^2E_-+p_+(x)x^2E_+$, and therefore
\[
 G_0-C=\sum_{\pm}\Bigl[p_\pm(S)\bigl(W_\pm-x^2E_\pm\bigr)
 +\bigl(p_\pm(S)-p_\pm(x)\bigr)x^2E_\pm\Bigr],
\]
where the sum has two terms, one for each sign. We estimate the four
operators which occur here. By Lemma~\ref{lem:poly}, applied to the
contractions $S$ and $x$,
\[
 \norm{p_\pm(S)}\le L,\qquad
 \norm{p_\pm(S)-p_\pm(x)}\le L\norm{S-x}\le L\tau ;
\]
by \eqref{eq:W}, $\norm{W_\pm-x^2E_\pm}\le\frac72\tau$; and
$\norm{x^2E_\pm}\le1$. Consequently
\[
 \norm{G_0-C}\le2\bigl(L\cdot\tfrac72\tau+L\tau\bigr)=9L\tau=:\gamma .
\]
(For $d\le2$ all this is trivial: $\II(t)=0$, so $A_\pm=0$ and
$G_0=C=0$.)

It remains to normalise, since $G_0$ need not have norm at most $1$.
We have $\norm C=\max\{\norm{A_-},\norm{A_+}\}\le1$, so
$\norm{G_0}\le1+\gamma$. Set
\[
 G=\frac{G_0}{1+\gamma}\in\II_1(S).
\]
Then
\[
 \norm{G-C}
 =\frac{\norm{(G_0-C)-\gamma C}}{1+\gamma}
 \le\frac{2\gamma}{1+\gamma}\le2\gamma=18L\tau.
\]
This proves (c), and the proof of the proposition is complete.
\end{proof}

\subsection{Three examples}
The three smallest cases isolate three features of the proof: the
first non-trivial pairing, the cancellation between the two ends, and
the first need for non-zero interior multipliers.

\begin{example}[The step for $d=1$]\label{ex:step-d1}
Let $K=\CC$ and $t=0$, and let $0<\tau\le1$. For $d=1$ the congruence
\eqref{eq:congruence} is empty, and we may take $\nu=2d-1=1$ and
$u_1=0$. So $D=3$, the space $K^D$ is $\CC^3$, with the slots spanned
by the standard basis vectors $e_0,e_1,e_2$, and $x=0$. By
\eqref{eq:y-def}, $y$ is $\tau$ times the forward shift:
\[
 ye_0=\tau e_1,\qquad ye_1=\tau e_2,\qquad ye_2=0 .
\]
Choose the cyclic vector $e=1$ for $t$. The grid has a single row
$g_{0j}=y^je_0=\tau^je_j$, and $Rg_{0j}=g_{0,j+1}$, so that $R=y$.
We may take $\varepsilon=1$, since $\norm R=\tau$, and obtain
\[
 S=x+\varepsilon R=y:\qquad
 e_0\longmapsto\tau e_1\longmapsto\tau^2e_2\longmapsto0 .
\]
The new block is $\tau$ times the forward shift of $\CC^3$. Split is
empty here, because $\II(t)=0$. For Reach, the operator
$\tau^{-2}S^2\in\II_1(S)$ maps $e_0$ to $e_2$ and the other basis
vectors to $0$, so that it pairs the first-slot component of $v$ with
the last-slot component of $w$; this is carried further in
Example~\ref{ex:first-levels}.
\end{example}

\begin{example}[The step for $d=2$: a debt and its repayment]
\label{ex:step-d2}
Let $K=\CC^2$ with orthonormal basis $e,f$, and let
\[
 te=\theta f,\qquad tf=0,\qquad 0<\theta<1,
\]
a block of size $2$ with cyclic vector $e$ and $\norm t=\theta$. Let
$0<\tau\le1-\theta$. For $d=2$ no non-zero multiplier is needed
(Example~\ref{ex:multipliers}); we take $\nu=2d-1=3$ and
$u_1=u_2=u_3=0$, so that $D=5$ and, by \eqref{eq:next-slot},
\[
 y[b]_0=\tau[b]_1-[tb]_0,\qquad
 y[b]_j=\tau[b]_{j+1}\quad(1\le j\le3),\qquad
 y[b]_4=[tb]_4 .
\]
We compute the bottom row $g_{0j}=y^j[e]_0$ of the grid. First,
$g_{01}=\tau[e]_1-\theta[f]_0$: besides moving $e$ to the next slot,
$y$ leaves the term $-\theta[f]_0$ behind in the first slot. Applying
$y$ repeatedly, and using $tf=0$, we find
\[
 g_{0j}=\tau^j[e]_j-\theta\tau^{j-1}[f]_{j-1}\qquad(1\le j\le4).
\]
The second term, created by the entry $-t$ of $y$ in the first slot,
is carried along one slot behind the first term, like a debt. In the
last slot it is repaid by the entry $+t$:
\[
 y\,g_{04}=\tau^4[te]_4-\theta\tau^3\cdot\tau[f]_4
 =\theta\tau^4[f]_4-\theta\tau^4[f]_4=0 .
\]
This is the identity $y^5=0$, seen on the vector $[e]_0$; it shows
why the two end contributions cancel when all interior multipliers
are zero. The top row of the grid is
$g_{1j}=xg_{0j}=\theta\tau^j[f]_j$, and one checks directly that the
ten vectors $g_{ij}$ form a basis of $K^5$: their leading-slot
components are $\tau^j e$ and $\theta\tau^j f$. The joining map $R$
sends $g_{1j}$ to $g_{0,j+1}$ and kills $g_{0j}$. For $j\le3$, divide
$Rg_{1j}=g_{0,j+1}$ by $\theta\tau^j$ to find $R[f]_j$; then use
$Rg_{0j}=0$ to find $R[e]_j$. This gives
\begin{align*}
 R[e]_0&=0,&
 R[e]_j&=[e]_j-\frac\theta\tau[f]_{j-1}\quad(1\le j\le4),\\
 R[f]_4&=0,&
 R[f]_j&=\frac\tau\theta[e]_{j+1}-[f]_j\quad(0\le j\le3),
\end{align*}
and $S=x+\varepsilon R$, with any $\varepsilon>0$ such that
$\varepsilon\norm R\le\tau$. For instance
\[
 S^2[e]_0=S\bigl(\theta[f]_0\bigr)
 =\varepsilon\bigl(\tau[e]_1-\theta[f]_0\bigr)=\varepsilon\,y[e]_0,
\]
in accordance with $S^2=\varepsilon y$. The chain of $S$ is
\[
 g_{00}\mapsto g_{10}\mapsto\varepsilon g_{01}\mapsto\varepsilon g_{11}
 \mapsto\varepsilon^2g_{02}\mapsto\cdots\mapsto\varepsilon^4g_{14}\mapsto0,
\]
of length $10$. Note that $R$ is not small: it contains the
coefficients $\theta/\tau$ and $\tau/\theta$, one of which is at
least $1$. It is the freely chosen factor $\varepsilon$ that makes
$S-x=\varepsilon R$ small.
\end{example}

\begin{example}[The step for $d=3$: the first genuine multipliers]
\label{ex:step-d3}
Let $(K,t)$ be a block of size $3$ with $\norm t\le\frac12$, and take
$\tau=\frac12$. Now $x^2=t^2\otimes I_D\ne0$, and the operator
$y_0=Z+\tau\cdot(\text{slot shift})$ of Section~\ref{sec:design}
is nilpotent, but $y_0^D=x^2y_0^{D-2}\ne0$. The debt
which the entry $-t$ creates in the first slot now has a second-order
part, involving $t^2$, which the entry $+t$ of the last slot does not
repay. By Example~\ref{ex:multipliers} it is repaid by the eight
multipliers $\frac i2,\frac i2,\frac i2,\frac i2,-\frac i2,-\frac i2,
-\frac i2,-\frac i2$ in the interior slots: with $D=10$ and
\[
 (u_0,u_1,\dots,u_9)=\bigl(-1,\tfrac i2,\tfrac i2,\tfrac i2,\tfrac i2,
 -\tfrac i2,-\tfrac i2,-\tfrac i2,-\tfrac i2,1\bigr),
\]
we have $\prod_j(1-u_jz)=(1-z^2)(1+\frac{z^2}4)^4\equiv1\pmod{z^3}$,
and the operator $y$ of \eqref{eq:y-def} satisfies $y^{10}=0$. The new
block $S$ acts on a space of dimension $dD=30$.
\end{example}

\subsection{Remarks on the step}

\begin{remark}[What each ingredient is for]\label{rem:anatomy}
The slot shift, with its non-zero weight $\tau$, makes the grid a
basis (Lemma~\ref{lem:grid-criterion}(b)). The congruence \eqref{eq:u}
makes the grid end after exactly $D$ columns, $y^D=0$, and this is
what allows $S$ to be a $d$th root of $\varepsilon y$. The entries
$\mp t$ in the two end slots make $y$ distinguish these slots by a
sign, and the smallness of the multipliers and of the weight $\tau$
keeps $y$ within $2\tau$ of $x(E_+-E_-)$ and makes it a contraction.
Two slots suffice for distinct ends; $D\ge3$ leaves an interior slot
between them, and the existence of such a slot is used in the proof
of \eqref{eq:zero-extensions-norm}. The converse in
Lemma~\ref{lem:grid-criterion}(c)
uses $D\ge d$. The stronger inequality $D\ge2d+1$ is used only in
Reach, where it ensures $Q-d^2\ge d^2+1$. Neither an orthogonal
cyclic basis nor any control of the basis $(g_{ij})$ is required: the
factor $\varepsilon$ absorbs the norm of the joining map $R$, whatever
it is, because $\varepsilon$ is chosen after $R$ is known. For the
same reason the proof gives no information on the size of
$\varepsilon$, nor on the size of the Reach constant $\mu$.
\end{remark}

\begin{remark}[Why Split cannot be exact]\label{rem:exact-split}
Let $C=A_-\oplus0\oplus\cdots\oplus0\oplus A_+$ with
$A_\pm\in\II(t)$. Every polynomial $G$ in $S$ commutes with
$y=\varepsilon^{-1}S^d$. The operator $C$ does not, unless it is
zero: for $b\in K$, \eqref{eq:next-slot} gives
\[
 (yC-Cy)[b]_0=\tau[A_-b]_1,\qquad
 (yC-Cy)[b]_{D-2}=-\tau[A_+b]_{D-1} ,
\]
because $C$ annihilates the interior slots, and $A_-$ commutes with
$t$. Hence $\norm{yC-Cy}\ge\tau\max\{\norm{A_-},\norm{A_+}\}$. On the
other hand, since $yG=Gy$ and $\norm y\le1$ by
\eqref{eq:y-contraction},
\[
 \norm{yC-Cy}=\norm{y(C-G)-(C-G)y}\le2\norm{C-G} .
\]
Therefore
\[
 \norm{C-G}\ge\frac\tau2\max\{\norm{A_-},\norm{A_+}\}
 \qquad\text{for every polynomial $G$ in }S .
\]
So Split is never exact for non-zero data, and an error of the order
of $\tau$ in Proposition~\ref{prop:step}(c) is unavoidable for this
operator $S$.
\end{remark}

\begin{remark}[{Why the ideal $\II(t)$}]\label{rem:square}
For $d\ge2$ the operator $x$ is \emph{not} a polynomial in $S$,
because it does not commute with $S$: by \eqref{eq:S-grid},
\[
 Sxg_{d-2,0}=Sg_{d-1,0}=\varepsilon g_{01}\ne0,\qquad
 xSg_{d-2,0}=xg_{d-1,0}=0 .
\]
By contrast, $y=\varepsilon^{-1}S^d$ is a polynomial in $S$, and so
is every sum of products of $S$ and $y$. This distinction between $x$
on the one hand and $S$ and $y$ on the other is what matters for
Split.
The operator $y$ is close to $Z=x(E_+-E_-)$,
which sees the two end slots only up to a sign. The sign is recovered
by comparing two \emph{quadratic} expressions, as in \eqref{eq:sign}:
$y^2$ is close to $x^2(E_++E_-)$ and $Sy$ is close to
$x^2(E_+-E_-)$. Hence this method gives Split for operators of the
form $p(t)t^2$, and the whole construction is carried out in the ideal
$\II(t)$ of the polynomials in $t$ without constant and linear term.
(We do not claim that another construction could not work with a
larger ideal.) For a block of size $1$ or $2$ the ideal is zero and
Split is trivial; this is why the construction may start with the
zero operator on $\CC$.
\end{remark}

\begin{remark}[The constants]\label{rem:constants}
The constants $2d+1$ and $18$ in Proposition~\ref{prop:step} are of no
importance and have not been optimised. All that matters for the
sequel is that the error in Split is at most a fixed multiple of
$L(t)\tau$.
\end{remark}

\section{Towers}\label{sec:tower}

The step is now iterated. We first isolate, in the definition of a
tower, the properties of the resulting sequence of blocks which the
passage to the limit requires, and show that towers exist. We then
construct the Hilbert space $\HH$ and the operator $T$ of
Theorem~\ref{thm:main} from a tower. The proof that $T$ has no
non-trivial closed invariant subspace is the subject of
Section~\ref{sec:limit}.

\subsection{Definition and existence}
Throughout, $(K_n,t_n)$, $n\ge0$, are blocks such that
$K_n=K_{n-1}^{D_n}$ for integers $D_n\ge3$ $(n\ge1)$. So $K_n$ is the
orthogonal sum of $D_n$ slots, each of which is a copy of $K_{n-1}$.
We write
\[
 \iota_n,\ \iota_n^-,\ \iota_n^+:K_{n-1}\to K_n,\qquad
 V_n^-,\ V_n^+:K_n\to K_{n-1}
\]
for the maps $\iota$, $\iota_\pm$ and $V_\pm$ of
Section~\ref{sec:slots}, formed with $K=K_{n-1}$ and $D=D_n$, and the
expressions $t_{n-1}\otimes I_{D_n}$ and
$A_-\oplus0\oplus\cdots\oplus0\oplus A_+$ refer to the $D_n$ slots of
$K_n$. We also write $d_n=\dim K_n$ for the size of the block
$(K_n,t_n)$; thus $d_n=d_0D_1D_2\cdots D_n$.

\begin{definition}[Tower]\label{def:tower}
A \emph{tower} consists of blocks $(K_n,t_n)$, $n\ge0$, with
$\norm{t_n}\le1$ and $K_n=K_{n-1}^{D_n}$ for integers $D_n\ge3$ $(n\ge1)$,
together with positive numbers $\tau_n,\mu_n,\Gamma_n$ $(n\ge1)$, such that
for every $n\ge1$:
\begin{enumerate}[label=\textup{(T\arabic*)},leftmargin=3.2em]
\item \emph{Near.} $\norm{t_n-t_{n-1}\otimes I_{D_n}}\le\tau_n$, and
 $\tau_{n+1}\le\tau_n/2$.
\item \emph{Reach.} If $v,w\in K_n$ satisfy $\norm v,\norm w\le2$ and
 $\norm{V_n^-v},\norm{V_n^+w}\ge\frac12$, then some $A\in\II_1(t_n)$ has
 $\re\ip{Av}{w}\ge\mu_n$.
\item \emph{Split.} For all $A_-,A_+\in\II_1(t_{n-1})$ some
 $A\in\II_1(t_n)$ has
 $\norm{A-(A_-\oplus0\oplus\cdots\oplus0\oplus A_+)}\le\Gamma_n$.
\item \emph{Schedule.} $2L(t_n)\,\tau_{n+1}\le\Gamma_{n+1}$ and
 $\sum_{m>n}\Gamma_m\le\mu_n/4$.
\end{enumerate}
A tower is called \emph{fast} if, in addition,
\begin{enumerate}[label=\textup{(T\arabic*)},leftmargin=3.2em,start=5]
\item \emph{Decay.} $2d_n\tau_{n+1}\le2^{-nd_n}$ for every $n\ge0$.
\end{enumerate}
\end{definition}

The numbers have the following meaning: $\tau_n$ bounds the
perturbation made at level $n$; $\mu_n$ is a \emph{Reach constant} for
the block $t_n$, that is, a lower bound for the pairings guaranteed by
Reach; and $\Gamma_n$ bounds the error of Split at level $n$. Axioms
(T1)--(T3) record the three properties of Proposition~\ref{prop:step}.
By the halving condition in (T1), $\tau_m\le2^{-(m-n-1)}\tau_{n+1}$
for $m>n$, and hence
\begin{equation}\label{eq:tau-sum}
 \sum_{m>n}\tau_m\le2\tau_{n+1}\qquad(n\ge0).
\end{equation}
Thus $2\tau_{n+1}$ bounds all the perturbations made after level $n$
together.

The schedule (T4) relates the different levels. Its first half
reserves $\Gamma_{n+1}$ for the cost of replacing $t_n$ by the limit
operator inside a canonical polynomial: the perturbation $2\tau_{n+1}$
is then multiplied by the coefficient bound $L(t_n)$
(Lemma~\ref{lem:transfer}). Its second half protects the gain $\mu_n$
obtained from Reach at level $n$: all the errors of Split made
\emph{after} level $n$ together consume at most a quarter of it. Both
conditions bound quantities of later levels in terms of quantities of
level $n$, which are already known when the later levels are
constructed. No condition bounds $L(t_n)$ from above or $\mu_n$ from
below. The same is true of the condition (T5), which will be used
only to prove that the limit operator is quasinilpotent.

\begin{proposition}[Towers exist]\label{prop:existence}
Let $(K_0,t_0)$ be a block with $\norm{t_0}<1$. There exists a fast
tower with initial block $(K_0,t_0)$ and with
$\tau_1\le\frac12(1-\norm{t_0})$.
\end{proposition}
\begin{proof}
The tower is constructed by induction. Suppose that for some $n\ge0$
the blocks $(K_m,t_m)$ ($0\le m\le n$) and the numbers
$\tau_m,\mu_m,\Gamma_m$ ($1\le m\le n$) have been constructed, in such
a way that
\begin{equation}\label{eq:norm-induction}
 \norm{t_n}\le\norm{t_0}+\tau_1+\cdots+\tau_n
\end{equation}
(for $n=0$ the sum is empty and nothing has been constructed except
the given block). Put $L_n=L(t_n)$ and $d_n=\dim K_n$, and choose a
number $\tau_{n+1}>0$ so small that
\begin{equation}\label{eq:schedule}
 \begin{aligned}
  &\tau_1\le\tfrac12\bigl(1-\norm{t_0}\bigr)\ \text{ if }n=0,\qquad
  \tau_{n+1}\le\tfrac12\tau_n\ \text{ if }n\ge1;\\
  &18L_n\tau_{n+1}\le2^{-n-3}\min\{\mu_1,\dots,\mu_n\}\ \text{ if }n\ge1;\\
  &2d_n\tau_{n+1}\le2^{-nd_n}.
 \end{aligned}
\end{equation}
These are finitely many upper bounds for $\tau_{n+1}$, and all the
quantities on which they depend are already known. Since
$\tau_m\le2^{-(m-1)}\tau_1$ for $1\le m\le n+1$, the inequality
\eqref{eq:norm-induction} gives
\[
 \norm{t_n}+\tau_{n+1}\le\norm{t_0}+\sum_{m=1}^{n+1}2^{-(m-1)}\tau_1
 <\norm{t_0}+2\tau_1\le1 .
\]
Hence Proposition~\ref{prop:step} applies to the block $(K_n,t_n)$
and to $\tau=\tau_{n+1}$. It produces an integer
$D_{n+1}\ge2d_n+1\ge3$, an operator $S$ on $K_n^{D_{n+1}}$ and a number
$\mu>0$. We put
\[
 K_{n+1}=K_n^{D_{n+1}},\qquad t_{n+1}=S,\qquad\mu_{n+1}=\mu,\qquad
 \Gamma_{n+1}=18L_n\tau_{n+1}.
\]
By Proposition~\ref{prop:step}(a),
$\norm{t_{n+1}}\le\norm{t_n\otimes I_{D_{n+1}}}+\tau_{n+1}
=\norm{t_n}+\tau_{n+1}$, which is \eqref{eq:norm-induction} for $n+1$
and also shows that $\norm{t_{n+1}}\le1$. This completes the induction
step.

It remains to verify the axioms. Properties (T1)--(T3) follow from
Proposition~\ref{prop:step}(a)--(c) and the first line of
\eqref{eq:schedule}, and (T5) is the third line. The first half of
(T4) is immediate from the definition of $\Gamma_{n+1}$, since
$2\le18$. For the second half, let $m>n\ge1$. The number $\tau_m$ was
chosen at stage $m-1\ge n$ of the induction, and the second line of
\eqref{eq:schedule} for that stage gives
\[
 \Gamma_m=18L_{m-1}\tau_m\le2^{-(m-1)-3}\mu_n=2^{-m-2}\mu_n .
\]
Hence $\sum_{m>n}\Gamma_m\le\mu_n\sum_{m>n}2^{-m-2}=2^{-n-2}\mu_n\le\mu_n/4$.
\end{proof}

\begin{remark}[The order of choices]\label{rem:order}
At stage $n$ of the induction the quantities are fixed in a strictly
non-circular order. The block $(K_n,t_n)$ is given; it determines
$d_n$, $L_n=L(t_n)$ and, if $n\ge1$, the Reach constant $\mu_n$. Only
then is $\tau_{n+1}$ chosen. Finally, inside
Proposition~\ref{prop:step}, come the multipliers and the number
$D_{n+1}$ of slots, the grid basis and the operator $R$, the weight
$\varepsilon$, and with them $t_{n+1}$ and $\mu_{n+1}$. A small value
of $\mu_{n+1}$ forces the \emph{next} perturbation $\tau_{n+2}$ to be
small; it cannot invalidate the choice of $\tau_{n+1}$, which has
already been made. For the same reason any further smallness
condition on $\tau_{n+1}$ which depends only on the blocks up to level
$n$ can be imposed freely; (T5) is an example.
\end{remark}

\begin{example}[The first two levels]\label{ex:first-levels}
Let us follow the construction from the smallest block,
$K_0=\CC$ and $t_0=0$. Then $d_0=1$ and $L(t_0)=1$, and for $n=0$ the
conditions \eqref{eq:schedule} read $\tau_1\le\frac12$ and
$2\tau_1\le1$. We choose $\tau_1=\frac12$.

\emph{Level $1$.} The step for the block $(\CC,0)$ was carried out in
Example~\ref{ex:step-d1}: $D_1=3$, and
\[
 K_1=\CC^3,\qquad t_1e_0=\tfrac12e_1,\qquad t_1e_1=\tfrac12e_2,\qquad t_1e_2=0 ,
\]
where $e_0,e_1,e_2$ is the standard basis. So $t_1$ is $\frac12$ times
the forward shift of $\CC^3$, and $d_1=3$. The ideal $\II(t_1)$
consists of the multiples of $t_1^2$, and $4t_1^2$ is the operator
which maps $e_0$ to $e_2$ and the other basis vectors to $0$. By
Example~\ref{ex:L},
\[
 L(t_1)=8 .
\]
The Reach constant can also be computed. The set $\II_1(t_1)$
consists of the operators $4\lambda t_1^2$ with $|\lambda|\le1$, and
$\ip{4\lambda t_1^2v}{w}=\lambda v_0\overline{w_2}$. Hence
\[
 \max_{A\in\II_1(t_1)}\re\ip{Av}{w}=|v_0|\,|w_2| .
\]
The hypotheses $\norm{V_1^-v}\ge\frac12$ and $\norm{V_1^+w}\ge\frac12$
of Reach mean that $|v_0|\ge1/(2\sqrt2)$ and $|w_2|\ge1/(2\sqrt2)$,
and both can hold with equality: take
$v=e_0/(2\sqrt2)$ and $w=e_2/(2\sqrt2)$, which also satisfy the
two upper norm bounds in (T2). Therefore the largest admissible
Reach constant is $\mu_1=\frac18$, and we may choose this value.
On the other hand, our prescription for the Split bound gives
$\Gamma_1=18L(t_0)\tau_1=9$, although Split at this level has error
zero since $\II(t_0)=0$. This causes no problem: the sums in (T4)
start strictly after a level $n\ge1$, so none of them includes
$\Gamma_1$.

\emph{Level $2$.} For $n=1$ the conditions \eqref{eq:schedule} read
\[
 \tau_2\le\tfrac14,\qquad
 18\cdot8\cdot\tau_2\le2^{-4}\mu_1=\tfrac1{128},\qquad
 6\tau_2\le\tfrac18 .
\]
The second one is the most restrictive, and we choose
\[
 \tau_2=\frac1{128\cdot18\cdot8}=\frac1{18\,432}.
\]
Now the step has to be applied to the block $(\CC^3,t_1)$ of size
$3$. As in Example~\ref{ex:step-d3}, the multipliers are
$\pm i/\sqrt m$, each taken $m$ times, where
$m=\tau_2^{-2}=18\,432^2=339\,738\,624$. Hence
\[
 D_2=2m+2=679\,477\,250,\qquad d_2=3D_2=2\,038\,431\,750 .
\]
By \eqref{eq:n-lower}, at least $2\tau_2^{-2}$ interior multipliers
are needed. Here $\tau_2^{-2}=m$ is an integer, and the choice above
attains the bound exactly. Thus no smaller number of slots is possible
for this value of $\tau_2$. With the choices
made in this example, $t_2$ is already a matrix with about
$2\cdot10^9$ rows.

We can even bound the next size from below before computing a Reach
constant for $t_2$. Substituting $n=2$ in (T5) gives
$\tau_3\le 2^{-2d_2}/(2d_2)$. Since $d_2\ge3$, the $D_3-2$
interior multipliers at level $3$ satisfy \eqref{eq:n-lower}; hence
\[
 D_3\ge 2+2\tau_3^{-2}\ge 2+8d_2^2\,2^{4d_2},
 \qquad d_3=d_2D_3,
 \qquad d_2=2\,038\,431\,750.
\]
This is only a lower bound. The exact dimension depends on further
choices: the schedule allows $\tau_3$ to be smaller, and the
multiplier lemma allows additional zero multipliers. Thus the
construction proves existence without requiring us to compute any
of these large matrices.
\end{example}

\subsection{The limit space}\label{sec:limit-space}
Fix a tower. The maps $\iota_n:K_{n-1}\to K_n$ are isometries, so we
may, and shall, identify each $K_{n-1}$ with its image in $K_n$: a
vector $b\in K_{n-1}$ is regarded as the element
\[
 \Bigl(\frac b{\sqrt2},0,\dots,0,\frac b{\sqrt2}\Bigr)
\]
of $K_n=K_{n-1}^{D_n}$, which lives in the first and in the last slot
of $K_n$, with equal components (Figure~\ref{fig:embedding}). With
this identification
\[
 K_0\subset K_1\subset K_2\subset\cdots,
\]
each space carrying the inner product induced by the next one. The
union $\bigcup_{n\ge0}K_n$ is then a vector space with an inner
product, and we define $\HH$ to be its completion. We call $\HH$ the
\emph{limit space} of the tower.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small]
 \fill[gray!30] (0,0) rectangle (1.5,0.8);
 \fill[gray!30] (7.5,0) rectangle (9,0.8);
 \draw[thick] (0,0) rectangle (9,0.8);
 \foreach \x in {1.5,3,4.5,6,7.5}{\draw (\x,0) -- (\x,0.8);}
 \node at (0.75,0.4) {$b/\sqrt2$};
 \node at (2.25,0.4) {$0$};
 \node at (3.75,0.4) {$0$};
 \node at (5.25,0.4) {$\cdots$};
 \node at (6.75,0.4) {$0$};
 \node at (8.25,0.4) {$b/\sqrt2$};
 \node at (0.75,-0.3) {\scriptsize slot $0$};
 \node at (2.25,-0.3) {\scriptsize slot $1$};
 \node at (3.75,-0.3) {\scriptsize slot $2$};
 \node at (8.25,-0.3) {\scriptsize slot $D_n-1$};
\end{tikzpicture}
\caption{A vector $b\in K_{n-1}$, regarded as an element of
$K_n=K_{n-1}^{D_n}$. Each cell is a copy of $K_{n-1}$.}
\label{fig:embedding}
\end{figure}

For readers who prefer not to identify spaces, here is a formal
version of this definition. For $m\le n$ let
$\iota_{n,m}=\iota_n\iota_{n-1}\cdots\iota_{m+1}:K_m\to K_n$, with
$\iota_{m,m}=I_{K_m}$; these maps are isometries, and
$\iota_{n,m}\iota_{m,l}=\iota_{n,l}$. Consider the pairs $(m,b)$ with
$m\ge0$ and $b\in K_m$, and call $(m,b)$ and $(m',b')$ equivalent if
$\iota_{n,m}b=\iota_{n,m'}b'$ for some, or equivalently for all,
$n\ge\max\{m,m'\}$. The equivalence classes form a vector space: to add two
classes, first represent both at a common level, add there, and take
the class of the sum. Isometric linearity makes the result independent
of the common level. The inner product is
$\ip{(m,b)}{(m',b')}=\ip{\iota_{n,m}b}{\iota_{n,m'}b'}$, which does
not depend on the choice of $n\ge\max\{m,m'\}$ because the maps
$\iota_n$ are isometries. The space $K_m$ is mapped isometrically
into this space by $b\mapsto(m,b)$, the images increase with $m$, and
their union is the whole space. The limit space $\HH$ is the
completion.

\smallskip
The space $\HH$ is a Hilbert space, and $\bigcup_nK_n$ is dense in it.
Choose a countable dense set in each finite-dimensional $K_n$;
their countable union is dense in $\HH$, so $\HH$ is separable.
Since $\dim K_n\ge3^n$, it is infinite-dimensional. Let $P_n$ be the
orthogonal projection of $\HH$ onto the finite-dimensional, hence
closed, subspace $K_n$. By \ref{F:dense},
\begin{equation}\label{eq:Pn}
 \norm{u-P_nu}\longrightarrow0\qquad(u\in\HH).
\end{equation}
With the identification of $K_{n-1}$ with a subspace of $K_n$, the
relations \eqref{eq:frame} for the end maps $V_n^\pm:K_n\to K_{n-1}$
become
\begin{equation}\label{eq:frame-n}
 V_n^\pm b=b\quad(b\in K_{n-1}),\qquad
 \norm{V_n^\pm}=\sqrt2,\qquad
 \tfrac12\bigl(\norm{V_n^-v}^2+\norm{V_n^+v}^2\bigr)\le\norm v^2
 \quad(v\in K_n).
\end{equation}
The first relation is the reason for the choice of the embedding: a
vector $b\in K_{n-1}$ with $\norm b\ge\frac12$, regarded as an element
of $K_n$, satisfies both hypotheses $\norm{V_n^-b}\ge\frac12$ and
$\norm{V_n^+b}\ge\frac12$ of Reach (T2).

\subsection{Amplification}\label{sec:amplification}
An operator on $K_n$ acts on $\HH$ by acting in the same way in every
copy of $K_n$. To make this precise, let $A\in\BB(K_n)$, and define
operators $A_m\in\BB(K_m)$ for $m\ge n$ by
\[
 A_n=A,\qquad A_{m+1}=A_m\otimes I_{D_{m+1}}\quad(m\ge n).
\]
Thus $A_{m+1}$ acts as $A_m$ in each of the $D_{m+1}$ slots of
$K_{m+1}$. By \eqref{eq:intertwine},
$A_{m+1}\iota_{m+1}=\iota_{m+1}A_m$; with our identification of $K_m$
with a subspace of $K_{m+1}$, this says that $A_{m+1}$ maps $K_m$
into itself and coincides with $A_m$ there. Hence the operators $A_m$
fit together to a linear map on $\bigcup_{m\ge n}K_m$. By
\eqref{eq:amp-norm}, $\norm{A_m}=\norm A$ for all $m$, so this map is
bounded, with norm $\norm A$, and it extends uniquely to an operator
\[
 \widehat A\in\BB(\HH),\qquad\norm{\widehat A}=\norm A,
\]
which we call the \emph{amplification} of $A$. By construction,
\begin{equation}\label{eq:hat}
 \widehat A\,|_{K_m}=A_m\quad(m\ge n);\qquad\text{in particular}\quad
 \widehat A\,|_{K_n}=A\quad\text{and}\quad
 \widehat{A\otimes I_{D_{n+1}}}=\widehat A .
\end{equation}
The last identity says that the operator $A\otimes I_{D_{n+1}}$ on
$K_{n+1}$ and the operator $A$ on $K_n$ have the same amplification.
Note that $\widehat A$ is very different from the extension of $A$ by
zero: it acts as $A$ in each of infinitely many mutually orthogonal
copies of $K_n$, which together span a dense subspace of $\HH$
(Appendix~\ref{app:copies}).

For example, amplifying $I_{K_n}$ gives the identity $I_\HH$.
Extending $I_{K_n}$ by zero on $K_n^\perp$, on the other hand, gives
the finite-rank projection $P_n$.

\begin{lemma}[Properties of the amplification]\label{lem:hat}
Let $A,B\in\BB(K_n)$ and $c\in\CC$. Then
\[
 \widehat{A+B}=\widehat A+\widehat B,\qquad
 \widehat{cA}=c\widehat A,\qquad
 \widehat{AB}=\widehat A\,\widehat B,\qquad
 \widehat{I_{K_n}}=I_\HH,\qquad
 \widehat{A^*}=\widehat A^{\,*}.
\]
In particular $\widehat{q(A)}=q(\widehat A)$ for every polynomial $q$.
Moreover every $K_m$ with $m\ge n$ reduces $\widehat A$; that is,
$P_m\widehat A=\widehat AP_m$.
\end{lemma}
\begin{proof}
By \eqref{eq:amp-norm} and induction on $m$, we have
$(A+B)_m=A_m+B_m$, $(cA)_m=cA_m$, $(AB)_m=A_mB_m$,
$(I_{K_n})_m=I_{K_m}$ and $(A^*)_m=(A_m)^*$ for all $m\ge n$. The
first four identities of the lemma follow, because two operators on
$\HH$ which agree on the dense subspace $\bigcup_mK_m$ are equal. For
the last one, let $u,v\in K_m$ with $m\ge n$. Then
\[
 \ip{\widehat Au}{v}=\ip{A_mu}{v}=\ip{u}{(A_m)^*v}=\ip{u}{(A^*)_mv}
 =\ip{u}{\widehat{A^*}v},
\]
and by density this holds for all $u,v\in\HH$; hence
$\widehat A^{\,*}=\widehat{A^*}$. The statement about polynomials
follows from the first four identities. Finally, $\widehat A$ maps
$K_m$ into itself by \eqref{eq:hat}, and so does
$\widehat A^{\,*}=\widehat{A^*}$; hence $K_m$ reduces $\widehat A$.
\end{proof}

\subsection{The limit operator}\label{sec:limit-operator}
We apply the amplification to the blocks of the tower. For each
$n\ge0$, the operator $\widehat t_n$ acts as $t_n$ in every copy of
$K_n$ in $\HH$. These operators do not extend one another: on
$K_{n+1}$ the operator $\widehat t_n$ is $t_n\otimes I_{D_{n+1}}$,
whereas $\widehat t_{n+1}$ is $t_{n+1}$, which is only close to it by
(T1). (If $t_{n+1}$ coincided with $t_n$ on $K_n$ for every $n$, the
limit operator would leave every $K_n$ invariant.) The operator
$\widehat t_n$ is nilpotent, because
$\widehat t_n^{\,d_n}=\widehat{t_n^{d_n}}=0$ by Lemma~\ref{lem:hat}.
By \eqref{eq:hat}, Lemma~\ref{lem:hat} and (T1),
\[
 \norm{\widehat t_{n+1}-\widehat t_n}
 =\norm{\widehat{t_{n+1}}-\widehat{t_n\otimes I_{D_{n+1}}}}
 =\norm{t_{n+1}-t_n\otimes I_{D_{n+1}}}\le\tau_{n+1}\qquad(n\ge0).
\]
For $M>n$ the triangle inequality now gives
\[
 \norm{\widehat t_M-\widehat t_n}
 \le\sum_{m=n+1}^M\tau_m\le2\tau_{n+1},
\]
where the last bound follows from \eqref{eq:tau-sum}. As
$\tau_{n+1}\to0$, this shows that $(\widehat t_n)$ is a Cauchy
sequence in the Banach space $\BB(\HH)$. Each approximant is a
contraction, and letting $M\to\infty$ in this estimate gives
\begin{equation}\label{eq:T}
 T=\lim_{n\to\infty}\widehat t_n\quad\text{exists in the operator norm},\qquad
 \norm T\le1,\qquad
 \norm{T-\widehat t_n}\le2\tau_{n+1}\quad(n\ge0).
\end{equation}
We call $T$ the \emph{limit operator} of the tower.

Each approximant $\widehat t_n$ has a great many invariant subspaces;
for instance every $K_m$ with $m\ge n$ reduces it. The limit operator
has no non-trivial closed invariant subspace, as we shall see. The link between the finite levels and the
limit is the following lemma, which says that the canonical polynomial
of an operator in $\II_1(t_N)$ takes almost the same value at $T$ as
at $\widehat t_N$. It is the only place where the first half of the
schedule (T4) is used.

\begin{lemma}[Transfer of polynomials]\label{lem:transfer}
Let $N\ge1$ and $A\in\II_1(t_N)$, with canonical polynomial $q_A$ as in
\eqref{eq:canonical}. Then
\[
 \norm{q_A(T)-\widehat A}\le\Gamma_{N+1}.
\]
\end{lemma}
\begin{proof}
Since $A=q_A(t_N)$, Lemma~\ref{lem:hat} gives
$\widehat A=q_A(\widehat t_N)$. Both $T$ and $\widehat t_N$ are
contractions on $\HH$, so Lemma~\ref{lem:poly}, \eqref{eq:T} and (T4)
give
\[
 \norm{q_A(T)-q_A(\widehat t_N)}\le L(t_N)\norm{T-\widehat t_N}
 \le2L(t_N)\tau_{N+1}\le\Gamma_{N+1}.\qedhere
\]
\end{proof}

\smallskip\noindent
\emph{The strong limit of the extensions by zero.}
The operator on $\HH$ which coincides with $t_n$ on $K_n$ and vanishes
on $K_n^\perp$, the \emph{extension of $t_n$ by zero}, is
$\widehat t_nP_n$, because $\widehat t_n$ coincides with $t_n$ on
$K_n$ by \eqref{eq:hat}. The operators $\widehat t_n$ and
$\widehat t_nP_n$ differ on $K_n^\perp$ when $t_n\ne0$, but for the
same blocks and the same embeddings they have the same limit on every
vector: for $u\in\HH$,
\begin{equation}\label{eq:zero-extensions}
 \norm{\widehat t_nP_nu-Tu}
 \le \norm{(\widehat t_n-T)P_nu}+\norm{T(P_nu-u)}
 \le 2\tau_{n+1}\norm u+\norm{u-P_nu}\longrightarrow0
\end{equation}
by \eqref{eq:T} and \eqref{eq:Pn}. Thus the extensions by zero
converge to $T$ \emph{strongly}, that is, on each fixed vector. They
do not converge to $T$ in the operator norm. Their distances from $T$
in this norm satisfy
\begin{equation}\label{eq:zero-extensions-norm}
 0\le \norm{T-\widehat t_nP_n}-\norm T\le 2\tau_{n+1}
 \quad(n\ge0),
 \qquad\text{and hence}\qquad
 \lim_{n\to\infty}\norm{T-\widehat t_nP_n}=\norm T .
\end{equation}
The key point is that $T$ has its full norm on the orthogonal
complement of every level:
\[
 \norm{T(I-P_n)}=\norm T\qquad(n\ge0).
\]
To see this, fix $n$. For each $m\ge n$, choose a unit vector
$b_m\in K_m$ with $\norm{t_mb_m}=\norm{t_m}$, and place it in the
first interior slot of $K_{m+1}$: put $u_m=[b_m]_1$. Such a slot
exists since $D_{m+1}\ge3$. The embedded $K_m$ uses only the two end
slots, so $u_m$ is a unit vector orthogonal to $K_m$ and hence to $K_n$.
By \eqref{eq:hat}, $\widehat t_mu_m=[t_mb_m]_1$. It follows that
\[
 \norm{T(I-P_n)}\ge\norm{Tu_m}
 \ge \norm{t_m}-\norm{T-\widehat t_m}.
\]
As $m\to\infty$, the right-hand side tends to $\norm T$, since
$\norm{t_m}=\norm{\widehat t_m}$ and $\widehat t_m\to T$ in norm.
The reverse inequality follows from $\norm{I-P_n}\le1$.

The extension by zero vanishes on $K_n^\perp$, so that
$(T-\widehat t_nP_n)(I-P_n)=T(I-P_n)$, and therefore
$\norm{T-\widehat t_nP_n}\ge\norm{T(I-P_n)}=\norm T$.
For the upper bound, write
\[
 T-\widehat t_nP_n=T(I-P_n)+(T-\widehat t_n)P_n
\]
and apply \eqref{eq:T} to the second term. This proves
\eqref{eq:zero-extensions-norm}. The limit $\norm T$ is positive: the
zero operator has non-trivial closed invariant subspaces, and $T$ has
none (Theorem~\ref{thm:tower}).

This is the precise reason for working with the amplifications. The
transfer of polynomials in Lemma~\ref{lem:transfer} needs convergence
in the operator norm. The estimate \eqref{eq:T} provides it for the
amplifications, whereas by \eqref{eq:zero-extensions-norm} the
extensions by zero stay at a distance of at least $\norm T$ from $T$.

\begin{remark}[Invariant subspaces do not survive the next level]
\label{rem:old-subspaces}
Let $n\ge1$, and let $M$ be a subspace of $K_{n-1}$ with
$0\ne M\ne K_{n-1}$; for instance, $M$ may be one of the invariant
subspaces of $t_{n-1}$. Then $M$, regarded as a subspace of $K_n$, is
not invariant under $t_n$. Indeed, choose unit vectors $b\in M$ and
$c\in K_{n-1}$ with $c$ orthogonal to $M$. Regarded as elements of
$K_n$, they satisfy $\norm{V_n^-b}=\norm{V_n^+c}=1$ by
\eqref{eq:frame-n}, so Reach (T2) gives a polynomial $A$ in $t_n$ with
$\re\ip{Ab}{c}\ge\mu_n>0$. If $M$ were invariant under $t_n$, the
vector $Ab$ would lie in $M$ and would be orthogonal to $c$.

This is the sense in which each stage of the construction destroys
the invariant subspaces of the preceding one. It says nothing about
those invariant subspaces of $t_n$ which do not come from $K_{n-1}$,
and nothing about the limit operator. For the latter we need the
tower theorem.
\end{remark}

\section{The tower theorem}\label{sec:limit}

Fix a tower, with limit space $\HH$ and limit operator $T$.
Given two unit vectors $\xi,\zeta$, we seek a polynomial $q$ for which
$q(T)\xi$ is not orthogonal to $\zeta$. Reach supplies such tests at a
finite level, but the lower bound $\mu_n$ may be much smaller than the
error in projecting $\xi,\zeta$ onto that level. We will therefore
choose two levels: a level $n$ at which we use Reach, and a later level
$N$ at which the projection error is small compared with the
\emph{already fixed} number $\mu_n$. The leaves connect these two
levels. Only the tower axioms (T1)--(T4) and the results of
Sections~\ref{sec:limit-space}--\ref{sec:limit-operator} are needed.

\subsection{Leaves}\label{sec:leaves}
Let $0\le n\le N$. Each of the spaces $K_m$, $n<m\le N$, is the sum of
$D_m$ slots, which are copies of $K_{m-1}$. Inside $K_N$ we single out
the copies of $K_n$ which are obtained by choosing, at every level
$m=N,N-1,\dots,n+1$, either the first or the last slot.

\smallskip\noindent
\emph{Strings and leaves.} A \emph{string} is a sequence
\[
 s=(s_{n+1},\dots,s_N)\in\{-,+\}^{N-n}
\]
of $N-n$ signs; there are $2^{N-n}$ strings, and for $N=n$ there is
only the empty string. For a string $s$ let
\[
 \iota^s=\iota_N^{s_N}\,\iota_{N-1}^{s_{N-1}}\cdots\iota_{n+1}^{s_{n+1}}
 :K_n\longrightarrow K_N ,
\]
interpreted as $I_{K_n}$ when $N=n$. Recall that $\iota_m^-$ and
$\iota_m^+$ are the isometric embeddings of $K_{m-1}$ onto the first
and the last slot of $K_m$. Thus $\iota^s$ is an isometry, and its
range $\iota^s(K_n)$ is the copy of $K_n$ inside $K_N$ which lies in
the first ($s_N=-$) or last ($s_N=+$) slot of $K_N$, inside that copy
of $K_{N-1}$ in its first or last slot according to $s_{N-1}$, and so
on down to level $n+1$. We call $\iota^s(K_n)$ the \emph{leaf} $s$,
and $\iota^s$ the \emph{leaf embedding}; see
Figure~\ref{fig:leaves}. Since $(\iota_m^\pm)^*\iota_m^\pm=I$ and
$(\iota_m^\mp)^*\iota_m^\pm=0$, we have, for strings $s,s'$,
\begin{equation}\label{eq:leaf-orth}
 (\iota^s)^*\iota^{s'}=
 \begin{cases}I_{K_n}&(s=s'),\\0&(s\ne s').\end{cases}
\end{equation}
(To see this, write out the product and simplify it from the middle:
the innermost factor is $(\iota_N^{s_N})^*\iota_N^{s'_N}$, which is
$I$ if $s_N=s'_N$ and $0$ otherwise; then continue with level $N-1$.)
So the $2^{N-n}$ leaves are mutually orthogonal subspaces of $K_N$,
and $\sum_s\iota^s(\iota^s)^*$ is the orthogonal projection of $K_N$
onto their sum. The sum of the leaves is a proper subspace of $K_N$
when $N>n$, because the interior slots are left out at every level.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small]
 \fill[gray!35] (0,0) rectangle (0.8,0.8);
 \fill[gray!35] (2.4,0) rectangle (3.2,0.8);
 \fill[gray!35] (6.8,0) rectangle (7.6,0.8);
 \fill[gray!35] (9.2,0) rectangle (10,0.8);
 \draw[thick] (0,0) rectangle (10,0.8);
 \foreach \x in {3.2,4.4,5.6,6.8}{\draw[thick] (\x,0) -- (\x,0.8);}
 \foreach \x in {0.8,1.6,2.4,7.6,8.4,9.2}{\draw (\x,0) -- (\x,0.8);}
 \node at (0.4,0.4) {$K_n$};
 \node at (2.8,0.4) {$K_n$};
 \node at (7.2,0.4) {$K_n$};
 \node at (9.6,0.4) {$K_n$};
 \node at (5.0,0.4) {$\cdots$};
 \node at (0.4,-0.3) {\scriptsize $(-,-)$};
 \node at (2.8,-0.3) {\scriptsize $(+,-)$};
 \node at (7.2,-0.3) {\scriptsize $(-,+)$};
 \node at (9.6,-0.3) {\scriptsize $(+,+)$};
 \draw[decorate,decoration={brace,amplitude=5pt}] (0,0.95) -- (3.2,0.95)
   node[midway,above=5pt] {\scriptsize first slot of $K_{n+2}$, a copy of $K_{n+1}$};
 \draw[decorate,decoration={brace,amplitude=5pt}] (6.8,0.95) -- (10,0.95)
   node[midway,above=5pt] {\scriptsize last slot of $K_{n+2}$, a copy of $K_{n+1}$};
 \draw[decorate,decoration={brace,amplitude=5pt,mirror}] (3.6,-0.15) -- (6.4,-0.15)
   node[midway,below=5pt] {\scriptsize interior slots of $K_{n+2}$};
\end{tikzpicture}
\caption{The four leaves for $N=n+2$. This is a schematic drawing:
only a few interior slots are indicated; their number and their
widths are not to scale. The space $K_{n+2}$ consists of $D_{n+2}$ slots, each of
which is a copy of $K_{n+1}$ and consists in turn of $D_{n+1}$ slots,
copies of $K_n$ (drawn only inside the two end slots). The four shaded
copies of $K_n$ are the leaves; they are labelled by the strings
$s=(s_{n+1},s_{n+2})$. A vector $a\in K_n$, regarded as an element of
$K_{n+2}$, has the component $a/2$ in each of the four leaves and
vanishes in all other cells.}
\label{fig:leaves}
\end{figure}

\smallskip\noindent
\emph{Old vectors are spread evenly over the leaves.} The inclusion
$K_n\subset K_N$ is the composition $\iota_N\cdots\iota_{n+1}$.
Expanding the product of the maps
$\iota_m=(\iota_m^-+\iota_m^+)/\sqrt2$ gives
\begin{equation}\label{eq:spread}
 \iota_N\iota_{N-1}\cdots\iota_{n+1}=2^{-(N-n)/2}\sum_s\iota^s .
\end{equation}
In words: a vector $a\in K_n$, regarded as an element of $K_N$, has
the same component $2^{-(N-n)/2}a$ in every leaf and vanishes outside
the leaves.

\smallskip\noindent
\emph{Leaf maps.} For a string $s$ set
\[
 V^s=V_{n+1}^{s_{n+1}}V_{n+2}^{s_{n+2}}\cdots V_N^{s_N}
 :K_N\longrightarrow K_n,
\]
interpreted as $I_{K_n}$ when $N=n$. Since
$V_m^\pm=\sqrt2\,(\iota_m^\pm)^*$, we have
\begin{equation}\label{eq:leaf-map}
 V^s=2^{(N-n)/2}\,(\iota^s)^* .
\end{equation}
Thus $V^su$ is the component of $u\in K_N$ in the leaf $s$,
transported back to $K_n$ and multiplied by $2^{(N-n)/2}$; we call
it the \emph{rescaled component} of $u$ in the leaf $s$. The
normalisation is chosen so that, by \eqref{eq:spread} and
\eqref{eq:leaf-orth}, the leaf maps are the identity on old vectors.

\smallskip\noindent
\emph{Averages over strings.} For a function $s\mapsto f(s)$ defined
on the set $\{-,+\}^{N-n}$ of strings, with values in $\RR$, in $\CC$
or in a space of operators, we write
\[
 \EE_sf(s)=2^{-(N-n)}\sum_{s\in\{-,+\}^{N-n}}f(s)
\]
for its \emph{average}, that is, its expectation when the string $s$
is chosen at random with the uniform distribution. With this notation
the properties of the leaf maps which we shall use are
\begin{equation}\label{eq:leaves}
 V^sa=a\quad(a\in K_n),\qquad
 \EE_s\norm{V^su}^2\le\norm u^2\quad(u\in K_N).
\end{equation}
The first was just explained. For the second, \eqref{eq:leaf-map}
gives $\EE_s\norm{V^su}^2=\sum_s\norm{(\iota^s)^*u}^2$, which is the
squared norm of the projection of $u$ onto the sum of the leaves.

\smallskip\noindent
\emph{Leafwise operators.} Given operators $A_s\in\BB(K_n)$, one for
each string $s$, the \emph{leafwise operator} with components $(A_s)$
is
\[
 C=\EE_s\,(V^s)^*A_sV^s=\sum_s\iota^sA_s(\iota^s)^*\in\BB(K_N),
\]
where the two expressions agree by \eqref{eq:leaf-map}. By
\eqref{eq:leaf-orth}, $C$ acts as $A_s$ on the leaf $s$, in the sense
that $C\iota^sa=\iota^sA_sa$ for $a\in K_n$, and as $0$ on the
orthogonal complement of the sum of the leaves. In particular
$\norm C=\max_s\norm{A_s}$, by \ref{F:diag}. Moreover
\begin{equation}\label{eq:leafwise-form}
 \ip{Cu}{u'}=\EE_s\ip{A_sV^su}{V^su'}\qquad(u,u'\in K_N).
\end{equation}
Leafwise operators are built up level by level. If $N>n$, write a
string as $s=(s',\pm)$ with $s'\in\{-,+\}^{N-1-n}$ and last sign
$s_N=\pm$. Then $\iota^s=\iota_N^\pm\iota^{s'}$, and therefore
\begin{equation}\label{eq:leafwise-rec}
 C=\sum_\pm\iota_N^\pm C_\pm(\iota_N^\pm)^*
  =C_-\oplus0\oplus\cdots\oplus0\oplus C_+,
 \qquad C_\pm=\sum_{s'}\iota^{s'}A_{(s',\pm)}(\iota^{s'})^*\in\BB(K_{N-1}),
\end{equation}
where $C_-$ and $C_+$ are the leafwise operators on $K_{N-1}$ with
components $(A_{(s',-)})_{s'}$ and $(A_{(s',+)})_{s'}$.
This has the block shape required for Split. There is still a point to
check: even if each $A_s$ belongs to $\II_1(t_n)$, we do not know that
$C_-$ or $C_+$ belongs to $\II_1(t_{N-1})$. The induction below
approximates those two operators first and applies Split to their
approximants.

\begin{lemma}[Leafwise operators are almost polynomials]\label{lem:leafwise}
Let $1\le n\le N$ and let $A_s\in\II_1(t_n)$ for every
$s\in\{-,+\}^{N-n}$. There exists $A\in\II_1(t_N)$ such that
\[
 \norm{A-\EE_s\,(V^s)^*A_sV^s}\le\sum_{n<m\le N}\Gamma_m .
\]
\end{lemma}
\begin{proof}
We use induction on $N$. For $N=n$ there is only the empty string, the
leafwise operator is $A_\emptyset$ itself, and we take
$A=A_\emptyset\in\II_1(t_n)$; the sum on the right-hand side is empty.
For $N>n$, write $C$ and $C_\pm$ as in \eqref{eq:leafwise-rec}. By the
induction hypothesis, applied to the two families $(A_{(s',-)})_{s'}$
and $(A_{(s',+)})_{s'}$, there are $A_-,A_+\in\II_1(t_{N-1})$ with
$\norm{A_\pm-C_\pm}\le\rho:=\sum_{n<m\le N-1}\Gamma_m$. Then, by
\ref{F:diag},
\begin{align*}
 \norm{C-(A_-\oplus0\oplus\cdots\oplus0\oplus A_+)}
 &=\norm{(C_--A_-)\oplus0\oplus\cdots\oplus0\oplus(C_+-A_+)}\\
 &=\max_\pm\norm{C_\pm-A_\pm}\le\rho ,
\end{align*}
and Split (T3) at level $N$ furnishes $A\in\II_1(t_N)$ within
$\Gamma_N$ of $A_-\oplus0\oplus\cdots\oplus0\oplus A_+$. Hence
$\norm{A-C}\le\rho+\Gamma_N$.
\end{proof}

Two different estimates are at work. The scalar pairing in
\eqref{eq:leafwise-form} is an \emph{average}: it will be enough to
obtain a positive pairing on a fixed proportion of the leaves and
take zero on the others. The operator norm error in combining two
branches, on the other hand, is their \emph{maximum}. Thus we pay
$\Gamma_m$ once per level, not once per leaf. The total
$\sum_{n<m\le N}\Gamma_m$ is bounded by $\mu_n/4$ by (T4), uniformly
in $N$.

\begin{example}[Two levels]\label{ex:leaves}
Let $N=n+2$, as in Figure~\ref{fig:leaves}. There are four leaves, and
a vector $a\in K_n$ has the component $a/2$ in each of them; the leaf
maps multiply the components by $2$ and so recover $a$. Suppose that
for two of the four strings $s$ we have operators $A_s$ with
$\re\ip{A_sV^sv}{V^sw}\ge\mu$, and that $A_s=0$ for the other two.
Then \eqref{eq:leafwise-form} gives
$\re\ip{Cv}{w}\ge\frac14(\mu+\mu)=\frac\mu2$. In terms of the actual
components $\frac12V^sv$ and $\frac12V^sw$ of $v$ and $w$ in the
leaves, each of the two leaves contributes at least $\mu/4$ to the
inner product. The same computation with $2^{N-n}$ leaves, at least
half of which carry such an operator, gives the same bound $\mu/2$
for every $N$.
\end{example}

\subsection{The theorem}

\begin{theorem}[Tower theorem]\label{thm:tower}
Let $T$ be the limit operator of a tower, acting on the limit space
$\HH$. For every pair of unit vectors $\xi,\zeta\in\HH$ there is a
polynomial $q\in z^2\,\CC[z]$ such that $\re\ip{q(T)\xi}{\zeta}>0$.
Consequently $T$ has no non-trivial closed invariant subspace.

More precisely, fix $n\ge1$ such that both $\norm{\xi-P_{n-1}\xi}$
and $\norm{\zeta-P_{n-1}\zeta}$ are at most $1/8$; such an $n$ exists
by \eqref{eq:Pn}. For every $N\ge n$ there is a polynomial $q\in z^2\,\CC[z]$ of degree less than $d_N$
such that
\[
 \norm{q(T)}\le1+\Gamma_{N+1},\qquad
 \re\ip{q(T)\xi}{\zeta}\ge\tfrac14\mu_n-\delta_N,\qquad
 \delta_N=\norm{\xi-P_N\xi}\,\norm{\zeta-P_N\zeta}.
\]
\end{theorem}

Here is the order of the choices. First fix $\xi,\zeta$, then fix $n$
using only a coarse approximation of these vectors. For each $N\ge n$,
project the vectors onto $K_N$ and compare their rescaled components
in the leaves with $P_{n-1}\xi$ and $P_{n-1}\zeta$. In at least half of
the leaves the rescaled components satisfy the hypotheses of Reach at
level $n$. Choose a polynomial
operator on each such leaf; use zero on all the others. Finally, merge
those operators using Split and apply polynomial transfer. At this
point increasing $N$ reduces the remaining projection error without
changing $\mu_n$.

\begin{proof}
The assertion about invariant subspaces follows from the positive pairing, as explained after
Theorem~\ref{thm:main}: if $M$ were a non-trivial closed invariant
subspace of $T$, unit vectors $\xi\in M$ and $\zeta\perp M$ would
satisfy $\ip{q(T)\xi}{\zeta}=0$ for every polynomial $q$.

Let $\xi,\zeta\in\HH$ be unit vectors, and let $n\ge1$ be as in the
second part of the statement. Thus
\[
 a=P_{n-1}\xi,\qquad b=P_{n-1}\zeta\qquad\text{satisfy}\qquad
 \norm{\xi-a}\le\tfrac18,\quad\norm{\zeta-b}\le\tfrac18,
\]
whence $\frac78\le\norm a,\norm b\le1$. This $n$ is kept fixed for the
rest of the proof, and we put $\mu=\mu_n$. For any $N\ge n$, set
\[
 v=P_N\xi,\qquad w=P_N\zeta,\qquad
 \delta_N=\norm{\xi-v}\,\norm{\zeta-w} .
\]
Then $\delta_N\to0$ as $N\to\infty$, again by \eqref{eq:Pn}. Since
$a\in K_{n-1}\subset K_N$, we have $a=P_Na$ and hence
$\norm{v-a}=\norm{P_N(\xi-a)}\le\frac18$; similarly
$\norm{w-b}\le\frac18$.

\smallskip\noindent
\emph{Step 1: in at least half of the leaves, $v$ and $w$ look like $a$
and $b$.}
We consider the leaves of $K_N$ which are copies of $K_n$, that is,
the strings $s\in\{-,+\}^{N-n}$. By \eqref{eq:leaves},
\[
 \EE_s\norm{V^sv-a}^2=\EE_s\norm{V^s(v-a)}^2\le\norm{v-a}^2\le\tfrac1{64}.
\]
A non-negative function whose average is at most $\frac1{64}$ can be
at least $\frac1{16}$ on at most a quarter of the strings
(Markov's inequality: if it were at least $\frac1{16}$ on more than
a quarter of the strings, its average would exceed
$\frac14\cdot\frac1{16}$). Hence $\norm{V^sv-a}\ge\frac14$ for at most
a quarter of the strings $s$, and similarly $\norm{V^sw-b}\ge\frac14$
for at most a quarter of them. Call $s$ \emph{good} if
$\norm{V^sv-a}<\frac14$ and $\norm{V^sw-b}<\frac14$, and \emph{bad}
otherwise; at least half of all strings are good. For every good
string, $\norm{V^sv}\le\norm a+\frac14\le\frac54\le2$, and using
$V_n^-a=a$ and $\norm{V_n^-}=\sqrt2$ from \eqref{eq:frame-n},
\[
 \norm{V_n^-V^sv}\ge\norm{V_n^-a}-\norm{V_n^-(V^sv-a)}
 \ge\norm a-\sqrt2\,\norm{V^sv-a}
 \ge\tfrac78-\tfrac{\sqrt2}4>\tfrac12 .
\]
Similarly $\norm{V^sw}\le\frac54\le2$ and $\norm{V_n^+V^sw}>\frac12$. Thus
the vectors $V^sv,V^sw\in K_n$ satisfy the hypotheses of Reach (T2) at
level $n$, which yields $A_s\in\II_1(t_n)$ with
\[
 \re\ip{A_sV^sv}{V^sw}\ge\mu\qquad(s\text{ good}).
\]
Set $A_s=0$ for all bad strings. By \eqref{eq:leafwise-form}, the
leafwise operator $C=\EE_s(V^s)^*A_sV^s$ satisfies
\begin{equation}\label{eq:half}
 \re\ip{Cv}{w}=\EE_s\re\ip{A_sV^sv}{V^sw}\ge\frac\mu2 ,
\end{equation}
because each good string contributes at least $\mu$ to the average,
each bad string contributes $0$, and at least half of the strings are
good.

\smallskip\noindent
\emph{Step 2: one polynomial for all leaves.}
Lemma~\ref{lem:leafwise} supplies $A\in\II_1(t_N)$ with
$\norm{A-C}\le\sum_{n<m\le N}\Gamma_m$. As $\norm v,\norm w\le1$,
we have $|\ip{(A-C)v}{w}|\le\norm{A-C}$, and \eqref{eq:half} yields
\[
 \re\ip{Av}{w}\ge\frac\mu2-\sum_{n<m\le N}\Gamma_m .
\]

\smallskip\noindent
\emph{Step 3: from $t_N$ to $T$.}
Let $q=q_A\in z^2\,\CC[z]$ be the canonical polynomial of $A$;
its degree is less than $d_N$ by \eqref{eq:canonical}. Both
$A$ and $q$ may depend on $N$. Let
$\widehat A$ be the amplification of $A$. By Lemma~\ref{lem:hat} the
space $K_N$ reduces $\widehat A$, and $\widehat A|_{K_N}=A$. Decompose
$\xi=v+(\xi-v)$ and $\zeta=w+(\zeta-w)$, with $v,w\in K_N$ and
$\xi-v,\zeta-w\in K_N^\perp$. Since $\widehat A$ maps $K_N$ into $K_N$
and $K_N^\perp$ into $K_N^\perp$, the two mixed terms
$\ip{\widehat Av}{\zeta-w}$ and $\ip{\widehat A(\xi-v)}{w}$ vanish, and
\[
 \ip{\widehat A\xi}{\zeta}=\ip{Av}{w}+\ip{\widehat A(\xi-v)}{\zeta-w}.
\]
As $\norm{\widehat A}=\norm A\le1$, this gives
\[
 \bigl|\ip{\widehat A\xi}{\zeta}-\ip{Av}{w}\bigr|
 \le\norm{\xi-v}\,\norm{\zeta-w}
 =\delta_N.
\]
By Lemma~\ref{lem:transfer}, $\norm{q(T)-\widehat A}\le\Gamma_{N+1}$.
Hence $\norm{q(T)}\le 1+\Gamma_{N+1}$ and
$|\ip{(q(T)-\widehat A)\xi}{\zeta}|\le\Gamma_{N+1}$.
Combining these bounds with Step~2 and with the second half of (T4),
we obtain
\[
 \re\ip{q(T)\xi}{\zeta}
 \ge\frac\mu2-\sum_{n<m\le N+1}\Gamma_m-\delta_N
 \ge\frac\mu2-\frac\mu4-\delta_N=\frac\mu4-\delta_N .
\]
Together with the bounds for the degree of $q$ and for $\norm{q(T)}$
obtained above, this is the second assertion of the theorem; it holds
for every $N\ge n$. The first assertion follows: the number
$\mu=\mu_n$ does not depend on $N$, whereas $\delta_N\to0$, so we can
choose one $N\ge n$ with $\delta_N<\mu/4$, and the polynomial obtained
at this level gives $\re\ip{q(T)\xi}{\zeta}>0$.
\end{proof}

\subsection{Remarks on the proof}

\begin{remark}[Why the leaves are needed]\label{rem:leaves}
One might try applying Reach directly to $v=P_n\xi$ and $w=P_n\zeta$.
In fact this works at level $n$: for $N=n$ the only string is the
empty one, and it is good since $\norm{v-a},\norm{w-b}\le1/8$.
Thus Reach gives $A\in\II_1(t_n)$ with $\re\ip{Av}{w}\ge\mu_n$.
Because $K_n$ reduces $\widehat A$, Step~3 gives the product error
$\delta_n$, and polynomial transfer gives
\[
 \re\ip{q_A(T)\xi}{\zeta}\ge\mu_n-\Gamma_{n+1}-\delta_n .
\]
The schedule controls $\Gamma_{n+1}$, but it does not compare
$\delta_n$ with $\mu_n$. Increasing $n$ to reduce $\delta_n$ also
changes $\mu_n$, so this estimate need not yield positivity.
Passing to the $2^{N-n}$ leaves at a later level $N$ decouples the
two parameters: in each good leaf $A_s$ adapts to the actual local
components $(V^sv,V^sw)$ while retaining the fixed coarse lower bound
$\mu_n$, Split merges all $2^{N-n}$ choices at a cost at most
$\mu_n/4$, and the truncation error $\delta_N$ tends to $0$ as
$N\to\infty$.
\end{remark}

\begin{remark}[The role of the two end slots]\label{rem:two-ends}
Reach treats its two vectors differently: it needs a component of $v$
in the first slot and a component of $w$ in the last slot. Since
$\xi$ and $\zeta$ are arbitrary, an old vector must be ready for
either role, and this is why the embedding $\iota_n$ places it in
both end slots. The factor $1/\sqrt2$ makes the embedding isometric,
and the factor $\sqrt2$ in $V_n^\pm$ recovers the old vector exactly.
Iterating the embeddings produces the binary tree of leaves, and Split
is precisely the statement that a single polynomial can act
independently on the two branches at each node of this tree.
\end{remark}

\begin{remark}[Why real parts]\label{rem:real-parts}
In Step~1 the contributions of the good leaves are added up. The
numbers $\re\ip{A_sV^sv}{V^sw}$ are at least $\mu$ on the good
leaves and zero on the others. The average over \emph{all} leaves is
therefore at least $\mu$ times the proportion of good leaves.
Complex numbers of modulus at least $\mu$ could cancel instead.
Equivalently, if Reach were phrased using moduli, one could first
multiply each $A_s$ by its own scalar of modulus one to make its
pairing positive real. This is allowed because $\II_1(t_n)$ is
unchanged under such multiplication. A single phase chosen only after
averaging would not prevent cancellation.
\end{remark}

\begin{remark}[Where each axiom is used]\label{rem:axioms}
Near (T1) is used to define the limit operator and to estimate
$\norm{T-\widehat t_N}$. Reach (T2) is used once, at the fixed level
$n$, in each good leaf. Split (T3) is used at each of the levels
$n+1,\dots,N$, in Lemma~\ref{lem:leafwise}. The first half of the
schedule (T4) is used in Lemma~\ref{lem:transfer}, and the second half
at the very end of the proof.
\end{remark}

\begin{remark}[The size of $q(T)$]\label{rem:qT}
The polynomial $q$ of the proof depends on $N$, and no bound for its
coefficients which is uniform in $N$ is available. Its value at $T$,
however, has norm at most $1+\Gamma_{N+1}$; division by
$1+\Gamma_{N+1}$ therefore gives a contraction. For a fixed pair
$\xi,\zeta$, the coarse gain $\mu_n$ stays fixed as $N$ increases
and $\delta_N$ tends to zero. There is no corresponding positive
lower bound for the pairing of \emph{all} unit pairs by such
contractions; see Proposition~\ref{prop:no-uniform}.
\end{remark}

\section[Quasinilpotence and completion of the proof]
{Quasinilpotence, and the proof of Theorem~\ref{thm:main}}
\label{sec:quasinilpotent}

So far only the axioms (T1)--(T4) of a tower have been used. In this
section we use the additional condition (T5) of a fast tower to show
that the limit operator is quasinilpotent, and we complete the proof
of Theorem~\ref{thm:main}.

\subsection{Two elementary lemmas}
Recall that an operator $A$ is quasinilpotent if
$\norm{A^k}^{1/k}\to0$ as $k\to\infty$. The first lemma says that it
is enough to check this along a sequence of exponents; the second
relates the definition to the spectrum.

\begin{lemma}\label{lem:subsequence}
Let $A$ be a bounded operator on a Hilbert space. Suppose that there are
integers $m_n\ge1$ and numbers $c_n>0$ with $c_n\to0$ such that
\[
 \norm{A^{m_n}}\le c_n^{\,m_n}\qquad\text{for all }n .
\]
Then $\norm{A^k}^{1/k}\to0$ as $k\to\infty$.
\end{lemma}
\begin{proof}
Fix $n$, write $m=m_n$, and set
$C_m=\max\bigl(\{1\}\cup\{\norm{A^j}:1\le j<m\}\bigr)$.
For $k\ge m$ write $k=\ell m+r$ with
$0\le r<m$. By submultiplicativity,
\[
 \norm{A^k}
 \le\norm{A^m}^{\ell}\,\norm{A^r}
 \le C_m c_n^{\,m\ell}.
\]
Take $k$th roots. With $m$ fixed, $C_m^{1/k}\to1$ and
$m\ell/k=1-r/k\to1$, because $r<m$. Thus
$\limsup_{k\to\infty}\norm{A^k}^{1/k}\le c_n$. This holds for every
$n$, and $c_n\to0$, so the upper limit is zero. When $A$ is a
contraction, as it is in our application, one can take $C_m=1$.
\end{proof}

\begin{lemma}\label{lem:spectrum}
Let $A$ be an operator on a non-zero Hilbert space $X$ with
$\norm{A^k}^{1/k}\to0$. Then $\sigma(A)=\{0\}$.
\end{lemma}
\begin{proof}
Let $\lambda\ne0$. Since
$\norm{\lambda^{-k-1}A^k}^{1/k}=|\lambda|^{-1-1/k}\norm{A^k}^{1/k}\to0$,
we have $\norm{\lambda^{-k-1}A^k}\le2^{-k}$ for all large $k$, so the
series
\[
 B_\lambda=\sum_{k=0}^\infty\lambda^{-k-1}A^k
\]
converges in the operator norm. Multiplying term by term,
\[
 (\lambda I-A)B_\lambda=\sum_{k=0}^\infty\lambda^{-k}A^k
 -\sum_{k=0}^\infty\lambda^{-k-1}A^{k+1}=I,
\]
and in the same way $B_\lambda(\lambda I-A)=I$. So $A-\lambda I$ is
invertible, and $\lambda\notin\sigma(A)$.

It remains to see that $A$ itself is not invertible. If it were, then
for every $k$ we would have
$1=\norm{I}=\norm{A^k(A^{-1})^k}\le\norm{A^k}\norm{A^{-1}}^k$, that is,
$\norm{A^k}^{1/k}\ge1/\norm{A^{-1}}>0$, contradicting the hypothesis.
\end{proof}

The converse follows from the spectral radius formula
$\lim_{k\to\infty}\norm{A^k}^{1/k}
=\sup\{|\lambda|:\lambda\in\sigma(A)\}$. We shall not need this
formula: the two elementary lemmas above suffice.

\subsection{The limit operator of a fast tower is quasinilpotent}

\begin{theorem}\label{thm:quasinilpotent}
Let $T$ be the limit operator of a fast tower, and let
$d_n=\dim K_n$. Then
\[
 \norm{T^{d_n}}\le2^{-nd_n}\qquad(n\ge0).
\]
Consequently $\norm{T^k}^{1/k}\to0$ as $k\to\infty$, and
$\sigma(T)=\{0\}$.
\end{theorem}
\begin{proof}
The block $t_n$ has size $d_n$, so $t_n^{d_n}=0$ by
\eqref{eq:block-basis}, and therefore
$\widehat t_n^{\,d_n}=\widehat{t_n^{d_n}}=0$ by Lemma~\ref{lem:hat}.
Both $T$ and $\widehat t_n$ are contractions. By \ref{F:telescope},
\eqref{eq:T} and (T5),
\[
 \norm{T^{d_n}}=\norm{T^{d_n}-\widehat t_n^{\,d_n}}
 \le d_n\norm{T-\widehat t_n}\le2d_n\tau_{n+1}\le2^{-nd_n}.
\]
This is the hypothesis of Lemma~\ref{lem:subsequence} with $m_n=d_n$
and $c_n=2^{-n}$. Hence $\norm{T^k}^{1/k}\to0$, and
$\sigma(T)=\{0\}$ by Lemma~\ref{lem:spectrum}.
\end{proof}

\begin{remark}[Rate, not just approximation]\label{rem:rate}
Every limit operator of a tower is a norm limit of the nilpotent
operators $\widehat t_n$. This alone does not imply quasinilpotence:
a norm limit of nilpotent operators need not be quasinilpotent
(Example~\ref{ex:weighted-nilpotent-limit}). What makes the argument
work is that the distance
$\norm{T-\widehat t_n}$ is small \emph{compared with the order of
nilpotency} $d_n$ of $\widehat t_n$, and this can be arranged because
$d_n$ is known when $\tau_{n+1}$ is chosen. More precisely, for any
prescribed sequence of positive numbers $c_n\to0$, we can impose
$2d_n\tau_{n+1}\le c_n^{\,d_n}$ at stage $n$. The same proof then gives
$\norm{T^{d_n}}^{1/d_n}\le c_n$. This prescribed bound is along the
indices $d_n$ produced by the construction; it is not a prescribed
rate for every exponent $k$.
\end{remark}

\begin{example}[Why norm approximation alone is insufficient]
\label{ex:weighted-nilpotent-limit}
Let $(e_j)_{j\ge1}$ be the standard orthonormal basis of $\ell^2$.
For $j\ge1$, let $\ord_2(j)$ be the greatest integer $a\ge0$ for
which $2^a$ divides $j$. Put $w_j=2^{-\ord_2(j)}$, and define the
weighted shift $W$ by $We_j=w_je_{j+1}$. Thus the first eight weights
are $1,\frac12,1,\frac14,1,\frac12,1,\frac18$. Since $0<w_j\le1$,
$W$ is a contraction: the images of the basis vectors are orthogonal.

For $r\ge1$, replace $w_j$ by zero whenever $2^r$ divides $j$, leaving
all other weights unchanged; call the resulting shift $W_r$. Every
run of $2^r$ consecutive indices contains a multiple of $2^r$, so
$W_r^{2^r}e_j=0$ for every $j$. Hence $W_r^{2^r}=0$. Each discarded
weight is at most $2^{-r}$, and the weight at $j=2^r$ is exactly
$2^{-r}$. Using orthogonality once more gives $\norm{W-W_r}=2^{-r}$.
In particular $W_r\to W$ in norm.

Nevertheless $W$ is not quasinilpotent. In fact, we can compute the
norm of every power. For $j,k\ge1$,
\[
 \norm{W^ke_j}=w_j\cdots w_{j+k-1}
   =2^{-\sum_{l=j}^{j+k-1}\ord_2(l)} .
\]
For each $a\ge1$, any $k$ consecutive positive integers contain at
least $\lfloor k/2^a\rfloor$ multiples of $2^a$, while the interval
$1,\dots,k$ contains exactly this many. Counting each $l$ once for
every $a\ge1$ with $2^a\mid l$, we see that the exponent sum is
smallest at $j=1$. Since the vectors $W^ke_j$ are orthogonal as $j$
varies, the largest of their norms is $\norm{W^k}$. Thus
\[
 \norm{W^k}=\norm{W^ke_1}
 =2^{-\sum_{a\ge1}\lfloor k/2^a\rfloor}=2^{-k+s_2(k)},
\]
where $s_2(k)$ is the number of ones in the binary expansion of $k$.
Indeed, a binary digit of value $2^b$ contributes
$2^{b-1}+\cdots+1=2^b-1$ to the sum of the floors (zero if $b=0$).
Since $s_2(k)\le1+\log_2 k$, taking $k$th roots gives
$\norm{W^k}^{1/k}\to1/2$. Thus $\norm{W^k}^{1/k}$ does not tend to
$0$. (By the spectral radius formula recalled after
Lemma~\ref{lem:spectrum}, the spectrum of $W$ therefore contains
numbers of modulus $1/2$; we do not use this.)

Compare the rates here
and in the tower: although $\norm{W-W_r}\to0$, the product of the
order of nilpotency $2^r$ and this error is always $1$. In the proof of
Theorem~\ref{thm:quasinilpotent}, the corresponding product
$d_n\norm{T-\widehat t_n}$ is at most $2^{-nd_n}$.
\end{example}

\subsection{Proof of Theorem~\ref{thm:main}}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The pair $(\CC,0)$ is a block of size $1$
(Example~\ref{ex:blocks}(c)). By Proposition~\ref{prop:existence}
there is a fast tower with this initial block. Let $\HH'$ be its
limit space and $T'$ its limit operator. By
Section~\ref{sec:limit-space}, $\HH'$ is a separable
infinite-dimensional complex Hilbert space, and:
\begin{itemize}[itemsep=2pt,topsep=4pt]
\item by the tower theorem (Theorem~\ref{thm:tower}), for every pair
 of unit vectors $\xi,\zeta\in\HH'$ there is a polynomial $q$
 divisible by $z^2$ with $\re\ip{q(T')\xi}{\zeta}>0$, and $T'$ has no
 non-trivial closed invariant subspace;
\item by Theorem~\ref{thm:quasinilpotent}, $\norm{T'^k}^{1/k}\to0$
 and $\sigma(T')=\{0\}$;
\item by \eqref{eq:T}, $\norm{T'}\le1$ and $T'$ is the limit in norm
 of the operators $\widehat t_n$, which are nilpotent.
\end{itemize}
So $T'$ has the properties (a), (b) and (c) on the space $\HH'$.
Now let $\HH$ be any separable infinite-dimensional complex
Hilbert space. Such a space has a countable orthonormal basis, and so
does $\HH'$; mapping one basis onto the other gives a unitary operator
$U:\HH'\to\HH$. Put $T=UT'U^{-1}$. Then $q(T)=Uq(T')U^{-1}$ for every
polynomial $q$, $\norm{T^k}=\norm{T'^k}$ for every $k$, and
$\ip{q(T)U\xi}{U\zeta}=\ip{q(T')\xi}{\zeta}$ for all
$\xi,\zeta\in\HH'$. Finally, if $B_n=\widehat t_n$ are the nilpotents
converging to $T'$, then $(UB_nU^{-1})^{d_n}=0$ and
$\norm{T-UB_nU^{-1}}=\norm{T'-B_n}\to0$. Hence $T$ has all three
properties on $\HH$.
\end{proof}

\begin{remark}[First properties of the operator]\label{rem:first-properties}
Let $T$ be any operator without non-trivial closed invariant
subspaces on a Hilbert space $\HH$ of dimension at least $2$. By the
two elementary cases of Section~\ref{sec:results}, such a space is
separable and infinite-dimensional. The following facts are immediate
and help to form a picture of such an operator.
\begin{itemize}[itemsep=2pt,topsep=4pt]
\item $T$ is not a multiple of the identity, since every subspace is
 invariant under such an operator.
\item No non-zero compact operator commutes with $T$: since $T$ is
 not a multiple of the identity, Lomonosov's theorem~\cite{Lom} would
 otherwise give a non-trivial closed invariant subspace. In particular
 $T$ is not compact, since it is non-zero and commutes with itself.
\item For every $\lambda\in\CC$ the operator $T-\lambda I$ is
 injective and has dense range. Indeed $\ker(T-\lambda I)$ and the
 closure of $\ran(T-\lambda I)$ are closed invariant subspaces of
 $T$; the first is not $\HH$ and the second is not $0$, because
 $T\ne\lambda I$. In particular $T$ has no eigenvalues.
\item Every non-zero vector $u$ is cyclic: the closed linear span of
 $u,Tu,T^2u,\dots$ is a non-zero closed invariant subspace, hence
 equal to $\HH$.
\item The adjoint $T^*$ has no non-trivial closed invariant subspace
 either, because a closed subspace $M$ is invariant under $T^*$ if and
 only if $M^\perp$ is invariant under $T$.
\end{itemize}
For the operator $T$ of Theorem~\ref{thm:main} this gives a distinction
from every finite stage. Each power $T^m$ is injective as a
composition of injective operators, so no power can be zero on the
non-zero space $\HH$. Thus $T$ is quasinilpotent but not nilpotent.
Moreover, $T$ cannot be surjective: together with injectivity that
would make it a bounded bijection between Hilbert spaces, with bounded
inverse by the bounded inverse theorem, whereas $0\in\sigma(T)$. Its
range is therefore dense and proper, and in particular is not closed.
\end{remark}

\section{Concluding remarks}\label{sec:remarks}

\subsection{The construction in retrospect}
Looking back, the proof consists of two parts, which meet only in the
definition of a tower.

The first part is finite-dimensional and algebraic. It is the step:
given a nilpotent matrix $t$ with a cyclic vector, one writes down an
auxiliary matrix $y$ on many copies of the underlying space, which
commutes with the amplification $x$ of $t$ and distinguishes the
first copy from the last by a sign. The slot shift in $y$ makes the
grid $x^iy^j[e]_0$ a basis, and the multipliers make the grid end
after exactly $D$ columns. A weighted path through the grid then gives
a new nilpotent matrix $S$ with a cyclic vector, of which $y$ is a
polynomial. The two properties of $S$ which matter are Reach, which
exploits the order of vectors in the long chain of $S$, and Split,
which uses the two quadratic expressions in $S$ and $y$ that
distinguish the end slots.

The second part is the passage to the limit. It uses no information
about the blocks beyond the four axioms of a tower. Its key idea is
to look at two given vectors on two scales at once: a coarse scale
$n$, at which Reach is applied, and a fine scale $N$, at which the
vectors are well approximated. The $2^{N-n}$ leaves connect the two
scales. The gains of the leaves are averaged, whereas the errors of
Split combine as a maximum at each level; this is why the gain
survives however many leaves there are.

What ties the two parts together is the order in which the parameters
are chosen: every block is completed before the size of the next
perturbation is fixed. For this reason no quantitative information
about the constants $L(t_n)$ and $\mu_n$ is ever needed.
Quasinilpotence is a by-product of the same freedom: once the size
$d_n$ of a block is known, the next perturbation can be made small
compared with it, and this is all that (T5) asks for.

\subsection{No uniform lower bound in the limit}
\label{sec:limits-of-control}
At each finite level, Reach gives a lower bound $\mu_n$ which is
uniform over a whole family of pairs of vectors. One may ask whether
the limit operator has a similar property: is there a number $c>0$
such that every pair of unit vectors is paired, with a lower bound
$c$, by a polynomial in $T$ of norm at most $1$? The answer is no,
and the reason is general.

\begin{proposition}\label{prop:no-uniform}
Let $B$ be a non-zero bounded operator on a Hilbert space $\HH$, and
suppose that $B$ is not \emph{bounded below}; that is, there is no
number $c>0$ with $\norm{Bu}\ge c\norm u$ for all $u\in\HH$. There
are unit vectors $\xi_j$ $(j\ge1)$ and a single unit vector $\zeta$
such that
\[
 \sup\bigl\{|\ip{A\xi_j}{\zeta}|: A\in\BB(\HH),\ AB=BA,\ \norm A\le1\bigr\}\longrightarrow0
    \qquad(j\to\infty).
\]
\end{proposition}
\begin{proof}
Since $B$ is not bounded below, we can choose unit vectors $\xi_j$
with $\norm{B\xi_j}\to0$. Since $B\ne0$, we can choose $\eta\in\HH$
with $B^*\eta\ne0$. Put $\zeta=B^*\eta/\norm{B^*\eta}$. For each
contraction $A$ commuting with $B$,
\[
 \bigl|\ip{A\xi_j}{\zeta}\bigr|
 =\frac{\bigl|\ip{BA\xi_j}{\eta}\bigr|}{\norm{B^*\eta}}
 =\frac{\bigl|\ip{AB\xi_j}{\eta}\bigr|}{\norm{B^*\eta}}
 \le\frac{\norm\eta}{\norm{B^*\eta}}\,\norm{B\xi_j} .
\]
The right-hand side is independent of $A$ and tends to zero.
\end{proof}

For the operator $T$ of Theorem~\ref{thm:main}, the range is not
closed (Remark~\ref{rem:first-properties}), so $T$ is not bounded
below. Indeed, a lower bound $\norm{Tu}\ge c\norm u$ with $c>0$
would make $(u_j)$ a Cauchy sequence whenever $(Tu_j)$ converges, and
the range would then be closed. Since every polynomial in $T$ commutes
with $T$, the proposition gives unit vectors $\xi_j,\zeta$ for which
\[
 \sup\bigl\{|\ip{q(T)\xi_j}{\zeta}|:q\in\CC[z],\ \norm{q(T)}\le1\bigr\}
 \longrightarrow0 .
\]

Thus Theorem~\ref{thm:main}(a) gives a positive pairing for each
prescribed pair of unit vectors, but no lower bound which is common
to all pairs. The proof never needs one: the lower bound $\mu_n$ which
it uses is fixed at a coarse level, before the fine level is chosen.

\subsection{Limitations of the construction}
\label{sec:limitations}
The operator $T$ is perfectly well defined once the choices of the
construction have been made, but it is not explicit in any practical
sense. For the choices made in Example~\ref{ex:first-levels}, starting
from the zero operator on $\CC$, the second block already has about
$2\cdot10^9$ rows, and the third is larger than any matrix one could
write down. The sizes of the later blocks depend
on the constants $\mu_n$, which are obtained from a compactness
argument; the proof gives no upper bound for these sizes.

The coupled-block construction, in the form presented here, uses
complex scalars: for $d\ge3$ the interior multipliers cannot all be
real (Remark~\ref{rem:complex}), even when we start with a real
matrix. This note is concerned with complex Hilbert spaces only; the
corresponding question for real Hilbert spaces is not discussed here.

\section*{AI disclosure}

The original construction of a Hilbert space counterexample to the
invariant subspace problem, given in \cite{CL}, is due to Claude
(Anthropic). Large language models, were subsequently used in the
preparation of this note: to help me understand the construction, to
convert my handwritten notes into a readable manuscript, and to review
successive versions. The reports which they produced led to a number
of corrections and additions. The author take full responsibility for the final manuscript.
\section*{Acknowledgements}

I would like to thank several colleagues at the University of Reading
for providing access to advanced versions of these large language
models, with special thanks to Michael Levitin. This is a preliminary
version; all comments are welcome.

\appendix
\renewcommand{\thesubsection}{\thesection.\arabic{subsection}}
\section{Complements}\label{app:complements}
This appendix answers four natural questions which are raised by the
main text. Nothing in it is used in the proof of
Theorem~\ref{thm:main}.

\subsection{The criterion is also necessary}\label{app:criterion}
After Theorem~\ref{thm:main} we saw that the second sentence of
part~(a) implies the first. The converse holds for every operator.

\begin{proposition}\label{prop:criterion-converse}
Let $T$ be a bounded operator on a complex Hilbert space $\HH$ of
dimension at least $2$, and suppose that $T$ has no non-trivial closed
invariant subspace. Then for every pair of unit vectors
$\xi,\zeta\in\HH$ there is a polynomial $q$, divisible by $z^2$, for
which $\ip{q(T)\xi}{\zeta}$ is a strictly positive real number.
\end{proposition}
\begin{proof}
For $u\ne0$ the set $\{p(T)u:p\in\CC[z]\}$ is a linear subspace which
contains $u$ and is mapped into itself by $T$. Its closure is a
non-zero closed invariant subspace, hence equal to $\HH$. Next,
$T\ne0$, since otherwise every line would be invariant; so $\ker T$
is a closed invariant subspace different from $\HH$, and therefore
$\ker T=0$. In particular $T^2\xi\ne0$. Applying the first step to
$u=T^2\xi$, we see that the vectors $p(T)T^2\xi$ are dense in $\HH$,
so they are not all orthogonal to $\zeta$. Choose $p$ with
$c=\ip{p(T)T^2\xi}{\zeta}\ne0$, and put
$q(z)=(\overline c/|c|)\,z^2p(z)$. Then
$\ip{q(T)\xi}{\zeta}=(\overline c/|c|)\,c=|c|>0$.
\end{proof}

\subsection{A bound for the constant \texorpdfstring{$L(t)$}{L(t)}}
\label{app:L}
The constant $L(t)$ of \eqref{eq:L} was shown to be finite by a
compactness argument. For a given block it can be bounded by ordinary
linear algebra. Let $(K,t)$ be a block of size $d\ge3$ with cyclic
vector $e$, and consider the linear map
\[
 J_e:\CC^{d-2}\longrightarrow K,\qquad
 J_e(a_2,\ldots,a_{d-1})=\sum_{i=2}^{d-1}a_i t^ie .
\]
It is injective, because the vectors $t^ie$ are linearly independent.
Let $\sigma_{\min}=\min\{\norm{J_e a}:\norm a_2=1\}$, where $\norm a_2$ denotes the
Euclidean norm of the coefficient vector $a$; the minimum is attained
on the compact unit sphere, and it is positive. Thus
$\norm{J_e a}\ge\sigma_{\min}\norm a_2$ for all $a$. If $A=\sum_ia_it^i$ has norm
at most $1$, then $J_e a=Ae$, so that $\norm a_2\le\norm e/\sigma_{\min}$, and the
Cauchy--Schwarz inequality gives
\[
 L(t)\le
 \max\Bigl\{1,\ \frac{\norm e}{\sigma_{\min}}
      \Bigl(\sum_{i=2}^{d-1} i^2\Bigr)^{1/2}\Bigr\}.
\]
The number $\sigma_{\min}$ is the least singular value of $J_e$; it may be very
small. This is a bound for a given block. By Example~\ref{ex:L} there
is no bound which depends only on the size of the block.

\subsection{How many multipliers are needed?}\label{app:count}
For $d\ge3$ and $0<\tau\le1$ let $\nu_{\min}(d,\tau)$ be the least
number $\nu$ of complex numbers $u_1,\dots,u_{\nu}$ of modulus at most
$\tau$ which satisfy the congruence \eqref{eq:congruence}, and let
$\nu_{\mathrm{alg}}(d,\tau)$ be the number of multipliers produced by
the proof of Lemma~\ref{lem:multipliers}, before any zeros are
appended. Let $r$ be the largest even integer which is strictly less
than $d$.

\begin{proposition}\label{prop:count}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $d=3$ and for $d=4$,
 $\nu_{\min}(d,\tau)=\nu_{\mathrm{alg}}(d,\tau)=2\lceil\tau^{-2}\rceil$.
\item For every $d\ge3$ there is a constant $C_d$, depending only on
 $d$, such that
 \[
  2\tau^{-r}\le \nu_{\min}(d,\tau)\le \nu_{\mathrm{alg}}(d,\tau)\le C_d\,\tau^{-r}
  \qquad(0<\tau\le1).
 \]
\end{enumerate}
\end{proposition}

So for fixed $d$ the number of slots required by the step grows like
$\tau^{-r}$ as $\tau\to0$. We do not determine $\nu_{\min}$ for $d\ge5$.

\begin{proof}
Let $u_1,\dots,u_{\nu}$ satisfy \eqref{eq:mult-bound} and
\eqref{eq:congruence}, and put $u_0=-1$, $u_{\nu+1}=1$ and
$P(z)=\prod_{j=0}^{\nu+1}(1-u_jz)$, so that $P\equiv1\pmod{z^d}$.

\emph{Power sums.} Since $P(0)=1$, we may divide by $P(z)$ for $z$
near $0$. Differentiating the product and expanding each term in a
geometric series gives
\[
 -z\frac{P'(z)}{P(z)}
 =\sum_{j=0}^{\nu+1}\frac{u_j z}{1-u_jz}
 =\sum_{k\ge1}\Bigl(\sum_{j=0}^{\nu+1}u_j^k\Bigr)z^k .
\]
As $P(z)=1+z^dH(z)$ for a polynomial $H$, the left-hand side has no
terms of degree less than $d$. Hence
\begin{equation}\label{eq:power-sums}
 \sum_{j=0}^{\nu+1}u_j^k=0\qquad(1\le k<d).
\end{equation}

\emph{The lower bound in (b).} Take $k=r$ in \eqref{eq:power-sums}.
As $r$ is even, the two end values contribute $2$, and therefore
\[
 2=\Bigl|\sum_{j=1}^{\nu}u_j^r\Bigr|
 \le\sum_{j=1}^{\nu}|u_j|^r\le\nu\tau^r .
\]

\emph{The lower bound in (a).} Let $d=3$ or $d=4$, and write
$u_j=\alpha_j+i\beta_j$ with real $\alpha_j,\beta_j$. The cases $k=1$ and $k=2$ of
\eqref{eq:power-sums} give $\sum_{j=1}^{\nu}u_j=0$ and
$\sum_{j=1}^{\nu}u_j^2=-2$. Taking the imaginary part of the first
identity and the real part of the second, we obtain
\[
 \sum_{j=1}^{\nu} \beta_j=0,\qquad
 \sum_{j=1}^{\nu} \beta_j^2=2+\sum_{j=1}^{\nu} \alpha_j^2\ge2.
\]
Let $\nu_+$ and $\nu_-$ be the numbers of indices $j$ with $\beta_j>0$ and
with $\beta_j<0$. The sum of the positive $\beta_j$ equals the sum of the
absolute values of the negative ones, and since $|\beta_j|\le\tau$ this
common value is at most $\tau\min\{\nu_+,\nu_-\}$. Thus
\[
 2\le \sum_{j=1}^{\nu} \beta_j^2
 \le \tau\sum_{j=1}^{\nu}|\beta_j|
 \le 2\tau^2\min\{\nu_+,\nu_-\}.
\]
It follows that $\nu_+\ge\lceil\tau^{-2}\rceil$ and
$\nu_-\ge\lceil\tau^{-2}\rceil$, hence
$\nu\ge2\lceil\tau^{-2}\rceil$. The family of
Example~\ref{ex:multipliers} has exactly this number of members, for
$d=3$ and for $d=4$. This proves (a).

\emph{The upper bound in (b).} Let $P_2,P_3,\dots$ be the polynomials
of the proof of Lemma~\ref{lem:multipliers}. Each $P_k$ is even. This
holds for $P_2=1-z^2$; if $k$ is odd, the coefficient $c$ of $z^k$ in
$P_k$ is therefore zero and $P_{k+1}=P_k$, and if $k$ is even, the
correcting factor $(1-a^kz^k)^m$ is even as well. Hence only the even
values $2\le k\le r$ add multipliers.

It remains to bound the coefficient $c$ at each stage independently of
$\tau$. For a polynomial $F(z)=\sum_jf_jz^j$ write $s(F)=\sum_j|f_j|$;
then $s(FG)\le s(F)s(G)$. In particular $|c|\le s(P_k)$, and, when
$c\ne0$, the binomial formula gives
\[
 s\bigl((1-a^kz^k)^m\bigr)
 =\Bigl(1+\frac{|c|}{m}\Bigr)^m\le e^{|c|}.
\]
Set $B_2=2$ and $B_{k+1}=B_k e^{B_k}$. Then $s(P_2)=2=B_2$, and
$s(P_k)\le B_k$ implies $s(P_{k+1})\le B_ke^{B_k}=B_{k+1}$. Thus
$|c|\le B_k$ at every stage, with $B_k$ independent of $\tau$. A
stage with even $k$ adds at most
$k\lceil |c|\tau^{-k}\rceil\le k(1+B_k\tau^{-k})$ multipliers.
Summing over the even $k\le r$ and using $\tau\le1$ gives the upper
bound, with $C_d=\sum_{2\le k\le r,\ k\ \mathrm{even}} k(1+B_k)$.
\end{proof}

\subsection{The limit space as an orthogonal sum of copies of
 \texorpdfstring{$K_n$}{Kn}}\label{app:copies}
In Section~\ref{sec:amplification} we said that the amplification
$\widehat A$ of an operator $A\in\BB(K_n)$ acts as $A$ in infinitely
many copies of $K_n$. Here is the precise statement. Consider one
step of the tower, from $K_m$ to $K_{m+1}=K_m^{D}$, where
$D=D_{m+1}$. Let $h_1=(1,0,\ldots,0,1)/\sqrt2\in\CC^D$, and complete
$h_1$ to an orthonormal basis $h_1,h_2,\ldots,h_D$ of $\CC^D$. For
each of these unit vectors $c=(c_0,\ldots,c_{D-1})$, the map
\[
 b\longmapsto(c_0b,\ldots,c_{D-1}b)
\]
is an isometry of $K_m$ into $K_m^D$. The ranges of these $D$
isometries are mutually orthogonal, and their dimensions add up to
$D\dim K_m$; so $K_m^D$ is their orthogonal sum. The first of them,
which belongs to $h_1$, is $K_m$ itself, embedded by $\iota_{m+1}$.
For $B\in\BB(K_m)$, the operator $B\otimes I_D$ maps
$(c_0b,\ldots,c_{D-1}b)$ to $(c_0Bb,\ldots,c_{D-1}Bb)$; so it acts as
$B$ in each of the $D$ copies.

Starting with $K_n$ and applying this at each level $m\ge n$, we keep
all the copies of $K_n$ already obtained and add new ones, orthogonal
to the old ones. In the limit, $\HH$ is the orthogonal sum of a
sequence of copies of $K_n$, and $\widehat A$ acts as $A$ in each of
them. In particular $\widehat A$ is unitarily equivalent to the
operator $(b_1,b_2,\dots)\mapsto(Ab_1,Ab_2,\dots)$ on the space of
square-summable sequences in $K_n$.

For readers familiar with tensor products, here is the same picture
in that language. For $m\ge1$ let
$h^{(m)}=(1,0,\ldots,0,1)/\sqrt2\in\CC^{D_m}$; this is the vector
$h_1$ above, for the step from $K_{m-1}$ to $K_m$. Under the
identification of $K_{m-1}^{D_m}$ with $K_{m-1}\otimes\CC^{D_m}$ we
have $\iota_mb=b\otimes h^{(m)}$. Hence $\HH$ is the incomplete
infinite tensor product, in the sense of von Neumann, of $K_0$ and the
spaces $\CC^{D_m}$ relative to the unit vectors $h^{(m)}$: the tensors
in which all but finitely many factors are equal to the reference
vectors $h^{(m)}$ span a dense subspace.
The amplification is $A\mapsto A\otimes I\otimes I\otimes\cdots$, so
$T=\lim_n\widehat t_n$ belongs to the uniformly hyperfinite (UHF)
$C^*$-algebra which is the norm closure of the increasing union of the
full matrix algebras $\{\widehat A:A\in\BB(K_n)\}$, $n\ge0$. The
representation of this algebra on $\HH$ is irreducible.
Indeed, if $C$ commutes with every amplified matrix, then by
Lemma~\ref{lem:hat} its compression $P_n C|_{K_n}$ commutes with every
matrix on $K_n$ and hence is scalar. On $\HH$ this says
$P_nCP_n=c_nP_n$ for some $c_n\in\CC$. For $m\ge n$ we have
$P_nP_m=P_mP_n=P_n$, and therefore
\[
 c_nP_n=P_nCP_n=P_n(P_mCP_m)P_n=c_mP_n .
\]
Since $K_n\ne0$, all the $c_n$ have a common value $c$.
For each $u\in\HH$,
\[
 \norm{P_nCP_nu-Cu}
 \le \norm C\,\norm{P_nu-u}+\norm{P_nCu-Cu}\longrightarrow0 .
\]
Thus $P_nCP_n\to C$ strongly, whereas $cP_n\to cI$ strongly.
The two limits agree, so $C=cI$.

\section{Index of notation}\label{sec:notation}
The following table lists the symbols which recur in the
construction, with the place where each is defined. General
conventions are collected in Section~\ref{sec:conventions}.
\begingroup\small
\renewcommand{\arraystretch}{1.12}
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}lp{0.52\textwidth}l@{}}
\hline
Symbol & Meaning & Defined in\\
\hline
\endfirsthead
\hline
Symbol & Meaning & Defined in\\
\hline
\endhead
$I_X$, $I_D$, $I$ & identity on a space $X$, $D\times D$ identity
 matrix, identity on the space at hand & \S\ref{sec:conventions}\\
$\BB(X)$, $P_M$, $A^*$ & bounded operators, orthogonal projection,
 adjoint & \S\ref{sec:conventions}\\
\ref{F:diag}--\ref{F:dense} & the four standard facts &
 \S\ref{sec:conventions}\\
$(K,t)$, $d$, $e$ & block, its size, a cyclic vector &
 Definition~\ref{def:block}\\
$\CC[t]$, $\II(t)$, $\II_1(t)$ & polynomials in $t$; those without
 constant and linear term; those of norm at most $1$ among the
 latter & \S\ref{sec:blocks}\\
$q_A$, $p_A$ & canonical polynomials of $A\in\II(t)$:
 $A=q_A(t)$, $q_A(z)=z^2p_A(z)$ & \eqref{eq:canonical}\\
$L(t)$ & coefficient bound for $\II_1(t)$ & \eqref{eq:L}\\
$u_j$, $\nu$ & interior multipliers and their number; $u_0=-1$ and $u_{D-1}=1$ belong to the end slots &
 Lemma~\ref{lem:multipliers}\\
$K^D$, $v_j$, $[b]_j$ & orthogonal sum of $D$ copies of $K$ (slots
 $0,\dots,D-1$), component in slot $j$, vector with $b$ in slot $j$ &
 \S\ref{sec:slots}\\
$A\otimes I_D$ & the operator acting as $A$ in every slot &
 \S\ref{sec:slots}\\
$\iota_\pm$, $E_\pm$ & embeddings onto, and projections onto, the
 first ($-$) and last ($+$) slot & \S\ref{sec:slots}\\
$\iota$, $V_\pm$ & diagonal embedding
 $b\mapsto(b/\sqrt2,0,\dots,0,b/\sqrt2)$; end maps
 $V_\pm=\sqrt2\,\iota_\pm^*$ & \S\ref{sec:slots}\\
\multicolumn{2}{@{}l}{$A_-\oplus0\oplus\cdots\oplus0\oplus A_+$\quad acts as $A_-$, $A_+$ in the end slots, as $0$ in between} & \S\ref{sec:slots}\\
$\tau$, $D$, $\mu$ & perturbation bound, number of slots, Reach constant & Proposition~\ref{prop:step}\\
$x$, $y$ & $t\otimes I_D$; auxiliary nilpotent operator &
 \eqref{eq:y-def}\\
$g_{ij}$, $Q$ & grid basis $x^iy^j[e]_0$; $Q=dD$, the size of the new block &
 \S\ref{sec:aux}, \S\ref{sec:joining}\\
$R$, $\varepsilon$, $S$ & joining map, coupling weight, new block
 $S=x+\varepsilon R$ & \S\ref{sec:joining}\\
$Z$, $W_\pm$, $\gamma$ & $x(E_+-E_-)$; $\frac12(y^2\pm Sy)$;
 $9L\tau$ & \S\ref{sec:step-proof}\\
$(K_n,t_n)$, $D_n$, $d_n$ & blocks of a tower, numbers of slots,
 $\dim K_n$ & Definition~\ref{def:tower}\\
$\tau_n$, $\mu_n$, $\Gamma_n$ & perturbation bound, Reach constant, bound for the Split error, at level $n$ & Definition~\ref{def:tower}\\
$\iota_n$, $\iota_n^\pm$, $V_n^\pm$ & the maps $\iota$, $\iota_\pm$,
 $V_\pm$ for $K_n=K_{n-1}^{D_n}$ & \S\ref{sec:tower}\\
$\HH$, $P_n$ & limit space, orthogonal projection onto $K_n$ &
 \S\ref{sec:limit-space}\\
$\widehat A$ & amplification of $A\in\BB(K_n)$ to $\HH$ &
 \S\ref{sec:amplification}\\
$T$ & limit operator, $T=\lim_n\widehat t_n$ & \eqref{eq:T}\\
$s$, $\iota^s$, $V^s$ & string of signs, leaf embedding, leaf map (rescaled component) &
 \S\ref{sec:leaves}\\
$\EE_s$ & average over all strings $s$ & \S\ref{sec:leaves}\\
$a$, $b$; $v$, $w$; $\delta_N$ & projections of $\xi$ and $\zeta$ on
 $K_{n-1}$; on $K_N$; the product $\norm{\xi-v}\norm{\zeta-w}$ &
 Theorem~\ref{thm:tower}\\
\hline
\end{longtable}
\endgroup

\end{document}